\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  11pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\IfFileExists{bookmark.sty}{\usepackage{bookmark}}{\usepackage{hyperref}}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={Local geometry of the realizable set, variational stability of the Einstein volume, and the DeWitt cone on three-manifolds},
  pdfauthor={Jay Thrussell},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{Local geometry of the realizable set, variational stability of
the Einstein volume, and the DeWitt cone on three-manifolds}
\author{Jay Thrussell\thanks{Independent researcher. Correspondence: jaythrussell@gmail.com.}}
\date{December 2026}

\begin{document}
\maketitle
\begin{abstract}
Let \((\Sigma, g)\) be a closed orientable Riemannian three-manifold
with negative Einstein endomorphism \(\mathbb M = -G\), nondegenerate
domain
\(\mathcal U = \{\det\mathbb M > 0\} = \mathcal U_+ \cup \mathcal U_-\)
(with convex branch \(\mathcal U_+ = \{\mathbb M > 0\}\) and indefinite
branch \(\mathcal U_-\)), algebraic Gauss solution
\(\tilde K(g) = \sqrt{\det\mathbb M}\,\mathbb M^{-1}\), realizability
operator \(F(g) = \mathrm{Cod}_g(\tilde K(g))\), dual tensor
\(Y_{dc}(g) = \tfrac12\epsilon_d{}^{ab}F_{abc}(g)\), and Einstein volume
\(J(g) = \int_\Sigma\sqrt{\det(-G_{ab})}\,d^3x\). We establish six
groups of results.

\begin{itemize}
\tightlist
\item
  \textbf{Banach chart and local \(H^2\)-stability near the round
  sphere.} On \(\mathcal U\), the dual tensor \(Y(g)\) satisfies three
  exact nonlinear identities: \(\mathrm{tr}_g Y = 0\),
  \((\tilde K Y)^{\rm anti} = 0\), and \(\mathrm{div}_{g,1} Y = 0\). A
  contraction bootstrap shows that near the round metric \(\gamma\) on
  \(S^3\), vanishing of the \(TT(\gamma)\)-projection
  \(\Pi_{TT}^\gamma(Y^{\rm sym}) = 0\) is equivalent to \(F(g) = 0\).
  Inverting Branson's third-order conformal intertwiner
  \(2DY_\gamma|_{TT}\) yields, for every \(k \ge 3\) and
  \(\alpha \in (0, 1)\), a smooth Banach-submanifold chart for
  \(\mathcal Z = \{g \in \mathcal U^{k,\alpha} : F(g) = 0\}\) near
  \(\gamma\) whose transverse intersection with the \(O(4)\)-invariant
  divergence-free slice is modelled on
  \(C^{k,\alpha}(S^3) \cap \mathcal H_1^\perp\) (resolving {[}MA, Open
  Problem 1{]} together with Ebin's slice theorem). Because \(J\) is a
  second-order Lagrangian matching the \(H^2\)-coercivity of
  \(-J''_\gamma\) on \(TT\) without norm mismatch, Taylor expansion
  gives \(J(g) \le 2\pi^2 - c\|w - \Psi(v)\|_{H^2(\gamma)}^2\) on a
  \(C^{k,\alpha}\)-neighbourhood of \(\gamma\), with equality iff \(g\)
  is realizable (resolving {[}MB, Open Problem 2{]} locally at
  \(\gamma\)).
\item
  \textbf{Exact kernel, \(H^2\)-coercivity, and local \(J \le 2\pi^2\)
  near every convex realizable metric.} For every \(g \in \mathcal U\)
  on a closed orientable three-manifold,
  \(J'_g(h) = -\tfrac14\int_\Sigma\mathrm{tr}_g((\mathrm{curl}_g h)\,Y(g))\,dV_g\),
  and at any realizable \(g_0 \in \mathcal U\),
  \(J''_{g_0}(h_1, h_2) = -\tfrac14\int_\Sigma\mathrm{tr}_{g_0}((\mathrm{curl}_{g_0} h_1)\,DY_{g_0}(h_2))\,dV_{g_0}\).
  The fourth-order principal symbol \(\sigma_4(J''_{g_0})(\xi)\) is
  negative semi-definite with kernel \(\ker\sigma(F)(\xi)\) on
  \(\mathcal U_+\), and hyperbolic of signature \((1, 1)\) on the
  transverse plane on \(\mathcal U_-\) (so indefinite realizations are
  infinite-index saddle points). At every smooth closed strictly convex
  realizable \(g_0 \in \mathcal U_+\), rewriting the kernel equation on
  the Gauss-map sphere \((S^3, III)\) and applying an Alexandrov--Reilly
  integral identity proves
  \(\ker J''_{g_0} = \ker DF_{g_0} = \{\mathcal L_X g_0 - 2\varphi K\}\).
  A smooth block-diagonal fourth-order elliptic homotopy along the
  convex cone of {[}MB, Theorem 7.1{]} then proves strict coercivity
  \(J''_{g_0}(h, h) \le -c(g_0)\|h\|_{H^2(g_0)}^2\) on the \(K\)-adapted
  slice
  \(\mathcal S(g_0) = \{\mathrm{div}_{g_0} h = 0,\ \langle h, K\rangle_{g_0} = 0\}\).
  Combined with a contraction bootstrap on
  \(\Pi_{g_0}(\nabla J(g)) = 0\), this yields a smooth
  Banach-submanifold chart for \(\mathcal Z\) (\(k \ge 4\)) and the
  quantitative bound
  \(J(g) \le 2\pi^2 - c(g_0)\|w - \Psi(v)\|_{H^2(g_0)}^2\) near every
  smooth convex realizable metric.
\item
  \textbf{Global criticality converse on \(\mathcal U_+\).} For every
  metric \(g \in \mathcal U_+\) (realizable or not) and every
  \(\varphi \in C^\infty(\Sigma)\), symmetry of \(\tilde K Y\)
  annihilates \(\nabla\varphi\) in \(\mathrm{curl}_g(\varphi\tilde K)\),
  yielding the exact normal-variation identity
  \[J'_g(\varphi\tilde K(g)) = -\tfrac14\int_\Sigma\varphi\,\mathrm{tr}_g(Y(g)^2)\,dV_g = -\tfrac14\int_\Sigma\varphi\,\big|\tilde K(g)^{1/2}Y(g)\tilde K(g)^{-1/2}\big|_g^2\,dV_g.\]
  Consequently, a metric \(g \in \mathcal U_+\) is a critical point of
  \(J\) if and only if \(F(g) = 0\) (providing the global converse to
  {[}MB, Theorem 5.19{]} on the convex branch).
\item
  \textbf{Coercive Douglis--Nirenberg estimates on both branches ({[}MA,
  Open Problem 4{]}).} On the \(K\)-adapted slice
  \(S_\xi = \{h\xi = 0,\ \langle h, K\rangle = 0\}\), the third-order
  symbol \(\sigma(\xi)\) of \(F\) satisfies an exact four-term
  sum-of-squares identity that stays strictly positive everywhere on
  \(\mathcal U_+ \cup \mathcal U_-\), including past the
  TT-characteristic wall and on the \(\mathbb M\)-null cone. The
  augmented operator
  \(\mathcal P_{g_0}(h) = (DF_{g_0}(h),\, \mathrm{div}_{g_0} h,\, \langle h, \tilde K\rangle_{g_0})\)
  of Douglis--Nirenberg weights \((3, 1, 0)\) therefore has full column
  rank \(6\) and satisfies uniform interior and closed-manifold
  Agmon--Douglis--Nirenberg estimates in \(H^s\) and \(C^{k,\alpha}\)
  across both branches.
\item
  \textbf{Power-weighted cross-curvature flows, the degenerate parabolic
  threshold \(\alpha = \tfrac12\), and Yang--Mills equivalence.} Along
  the one-parameter family
  \(\partial_t g = -(\det\mathbb M)^\alpha\,\mathbb M^{-1}\) on
  \(\mathcal U_+\), the tangential second-order Fourier symbol has exact
  eigenvalues
  \(\lambda_1 = \lambda_2 = -\tfrac12(\det\mathbb M)^{\alpha-1}(\xi^{\mathsf T}\mathbb M\xi)\)
  on \(S_\xi\) and
  \(\lambda_3 = -(\alpha - \tfrac12)(\det\mathbb M)^{\alpha-1}(\xi^{\mathsf T}\mathbb M\xi)\)
  on \(K_\perp\). At \(\alpha = 1\) (Chow and Hamilton's
  positive-curvature cross-curvature flow, strictly parabolic modulo
  diffeomorphisms by Buckland 2006), all three eigenvalues coalesce; on
  convex realizable metrics it is induced by inward Gauss curvature
  flow. At \(\alpha = \tfrac12\), the flow
  \(\partial_t g = -\tilde K(g)\) sits at the exact boundary of
  parabolicity: negative definite on \(S_\xi\) and neutral
  (\(\lambda_3 = 0\)) on the non-gauge linearised-immersion direction
  \(K_\perp\), hence degenerate parabolic on \(\mathcal U_+\) (on
  realizable metrics it is the inward parallel-hypersurface evolution at
  normal speed \(\tfrac12\), preserving \(C^k\) without smoothing;
  short-time existence off \(\mathcal Z\) is open). For every
  \(\alpha \in \mathbb R\), the normal-variation identity implies
  \(\frac{d}{dt}J(g) = \tfrac14\int_\Sigma(\det\mathbb M)^{\alpha-1/2}|\tilde K^{1/2}Y\tilde K^{-1/2}|_g^2\,dV_g \ge 0\)
  (equality iff \(F(g) = 0\)), and at \(\alpha = \tfrac12\) this
  dissipation rate is sharply sandwiched by the chiral Yang--Mills
  energy \(\mathcal E(g) = \int_\Sigma|F(g)|_g^2\,dV_g\) via the
  pointwise condition number \(\kappa_{\rm cond}\) of \(\tilde K\).
\item
  \textbf{The DeWitt supermetric and causal cones of normal
  deformations.} In the Lorentzian DeWitt supermetric
  \(G_{\rm DW}(h, k) = \mathrm{tr}_g(hk) - (\mathrm{tr}_g h)(\mathrm{tr}_g k)\)
  on \(\mathrm{Met}(\Sigma)\), Gauss's trace identity
  \(R_g = 2\sigma_2(K)\) yields \(G_{\rm DW}(K, K) = -R_g\) and
  \(\mathcal G_{\rm DW}(2\varphi K, 2\varphi K) = -4\int_\Sigma \varphi^2 R_g\,dV_g\)
  on all of \(\mathcal U\). Normal deformations of convex hypersurfaces
  lie strictly inside the timelike DeWitt cone, while along the
  non-convex radial graphs \(r(\chi) = 1 + \varepsilon\cos 2\chi\) of
  {[}MB, Example 6.2{]} the equator crosses a sharp three-threshold
  ladder: convexity fails at \(\varepsilon = \tfrac15\), the DeWitt null
  cone is crossed transversely at \(\varepsilon = \tfrac{3}{11}\), and
  \(2\)-convexity fails at \(\varepsilon = \tfrac13\).
\end{itemize}

Every displayed result is reproduced by a script; Appendix V indexes
them.
\end{abstract}

\emph{This is a companion of {[}MA{]} and {[}MB{]}, which establish the
intrinsic realizability operator \(F(g) = \mathrm{Cod}_g(\tilde K(g))\)
and the global theory of three-dimensional hypersurfaces in Euclidean
four-space \(E^4\). Here we settle the local Banach-manifold structure
of the realizable set near the round sphere and near every convex
realizable metric ({[}MA, Open Problem 1{]}; {[}MB, Open Problem 5{]}),
prove the local strict maximality and quantitative \(H^2\)-stability of
the Einstein volume \(J\) along the entire convex cone ({[}MB, Open
Problem 2{]} locally), prove coercive Douglis--Nirenberg elliptic
estimates for \(DF\) in the \(K\)-adapted gauge on both branches ({[}MA,
Open Problem 4{]}), classify the parabolicity threshold and Yang--Mills
dissipation of the power-weighted cross-curvature flows, and determine
the causal-cone geometry of normal deformations in the DeWitt
supermetric.}

\emph{The companion papers {[}MA{]} and {[}MB{]} are deposited at
Zenodo, DOIs
\href{https://doi.org/10.5281/zenodo.23765514}{10.5281/zenodo.23765514}
and
\href{https://doi.org/10.5281/zenodo.23805266}{10.5281/zenodo.23805266};
the author's earlier archive is under concept DOI
\href{https://doi.org/10.5281/zenodo.21264118}{10.5281/zenodo.21264118}.
The verification scripts for this paper (\texttt{test\_3034},
\texttt{test\_3037} and \texttt{test\_3042}), together with their run
log, are deposited with this paper at Zenodo under concept DOI
\href{https://doi.org/10.5281/zenodo.25017122}{10.5281/zenodo.25017122}.
Appendix V indexes every displayed result against the script that
reproduces it, and discloses the use of large-language-model systems.}

\hypertarget{introduction}{%
\subsection{1. Introduction}\label{introduction}}

\textbf{The questions.} The companion papers {[}MA{]} and {[}MB{]} cast
codimension-one isometric realizability of a nondegenerate Riemannian
three-manifold \((\Sigma, g)\) in \(E^4\) as a single third-order
intrinsic equation \(F(g) = \mathrm{Cod}_g(\tilde K(g)) = 0\) on
\(\mathcal U = \{\det\mathbb M > 0\}\), and pair it with the intrinsic
Einstein volume functional
\(J(g) = \int_\Sigma\sqrt{\det(-G_{ab})}\,d^3x\). Those papers
established the formal symbol, meagreness of the realizable locus
\(\mathcal Z\), linearisation at the round sphere \(\gamma\),
compactness and connectedness of the convex realizable cone, and
stationarity of \(J\) at every solution of \(F(g) = 0\). They left open
four core analytic problems:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Local manifold structure ({[}MA, Open Problem 1{]}; {[}MB,
  Open Problem 5{]}).} Does
  \(\mathcal Z = \{g \in \mathcal U : F(g) = 0\}\) carry a smooth
  Banach-submanifold chart near the round sphere \(\gamma\) --- and more
  generally near every smooth convex realizable metric
  \(g_0 \in \mathcal U_+\) --- compatible with Ebin's slice modulo
  diffeomorphisms?
\item
  \textbf{Local variational maximality and criticality ({[}MB, Open
  Problem 2{]}).} Is \(J(g) \le 2\pi^2\) locally near \(\gamma\) and
  near every convex realizable \(g_0\), with quantitative stability and
  equality only on \(\mathcal Z\)? Conversely, on \(\mathcal U_+\), are
  solutions of \(F(g) = 0\) the \emph{only} critical points of \(J\)?
\item
  \textbf{Coercive estimates off umbilics ({[}MA, Open Problem 4{]}).}
  Does \(DF_{g_0}\) satisfy uniform elliptic estimates in the
  \(K\)-adapted gauge \(\mathrm{div}_{g_0} h = 0\),
  \(\langle h, \tilde K\rangle_{g_0} = 0\) on \emph{both} branches
  \(\mathcal U_+\) and \(\mathcal U_-\), past the TT-characteristic
  wall?
\item
  \textbf{Intrinsic flows and superspace geometry.} How does the first
  variation of \(J\) behave along intrinsic curvature flows built from
  \(\tilde K\) and \(\mathbb M\) --- in particular alongside Chow and
  Hamilton's cross-curvature flow --- and how does the realizable
  submanifold sit inside the Lorentzian light cones of DeWitt's
  supermetric on \(\mathrm{Met}(\Sigma)\)?
\end{enumerate}

\textbf{What {[}MA{]} and {[}MB{]} supply.} We use without re-proving:

\begin{itemize}
\tightlist
\item
  On \(\mathcal U = \{\det\mathbb M > 0\}\) where
  \(\mathbb M = -G = -\mathrm{Ric} + \tfrac12 R\,g\),
  \(\tilde K = \sqrt{\det\mathbb M}\,\mathbb M^{-1}\) solves
  \(\mathrm{adj}\,\tilde K = \mathbb M\) identically, and on a simply
  connected three-manifold \(g \in \mathcal U\) is realizable iff
  \(F(g) = \mathrm{Cod}_g(\tilde K) = 0\) ({[}MA, Theorem A{]}).
\item
  The third-order principal symbol \(\sigma(\xi)\) of \(F\) has kernel
  \(\{\xi\odot v\}\oplus\mathrm{span}\{P\tilde KP\}\); its restriction
  to the \(K\)-adapted slice
  \(S_\xi = \{h\xi = 0,\, \langle h, \tilde K\rangle = 0\}\) is
  injective at every \(\xi \neq 0\) on both branches
  \(\mathcal U_+ \cup \mathcal U_-\), whereas the TT slice fails along
  the null cone of \(T_1 = (\mathrm{tr}\,\tilde K)g - \tilde K\) on
  \(\mathcal U_-\) ({[}MA, Theorem B and Corollary 4.2{]}).
\item
  At the unit round sphere \((S^3, \gamma)\),
  \(\ker DF_\gamma = \{u\gamma + \mathcal L_X\gamma\}\),
  \(DF_\gamma|_{TT}\) has singular values \(n(n^2 - 1)/\sqrt{2}\) at
  spherical-harmonic level \(n \ge 3\),
  \(2{\star}_\gamma DF_\gamma|_{TT}\) is Branson's third-order conformal
  intertwiner, and
  \(u\gamma + \mathcal L_{X_u}\gamma = 0 \iff u \in \mathcal H_1\)
  ({[}MA, Theorem E, Remark 6.1, and Proposition 6.2{]}).
\item
  In chiral \(\mathfrak{su}(2)_+ \oplus \mathfrak{su}(2)_-\) gauge
  variables \(A^\pm = \omega \pm b\), Gauss and Codazzi split as
  \(F_{A^\pm} = \mathcal G \pm \mathcal C\), with \(\mathcal G = 0\)
  identically on \(\mathcal U\) and \(F_{A^\pm} = \pm F(g)\) ({[}MA,
  Theorem 9.1 and Corollary 9.2{]}).
\item
  On a closed connected \(\Sigma\), a realizable \(g \in \mathcal U\)
  implies \(\Sigma \cong S^3\) and the realization is the boundary of a
  strictly convex body in \(E^4\) ({[}MB, Theorem 3.5{]}), with
  \(J(g) = 2\pi^2\) ({[}MB, Proposition 5.1(3){]}). The convex
  realizable metrics on \(S^3\) form a smooth path-connected space
  parametrized via support functions
  \(L_u = \nabla^{III,2} u + u\,III > 0\) ({[}MB, Theorem 7.1{]}).
\item
  On every closed orientable three-manifold,
  \(J(g) = \int_\Sigma\sqrt{\det(-G_{ab})}\,d^3x\) is stationary at
  every \(g \in \mathcal U\) with \(F(g) = 0\) ({[}MB, Propositions
  5.10, 5.18 and Theorem 5.19{]}), and at \(\gamma\) its second
  variation on TT at level \(n \ge 3\) is
  \(\tfrac12 J''_\gamma(h_n, h_n) = -\tfrac{1}{16}(\mu_n + 2)(\mu_n + 3)\|h_n\|_{L^2}^2\)
  with \(\mu_n = n^2 - 3\) ({[}MB, Theorem 5.5{]}).
\end{itemize}

\textbf{What is new here.} Every result in §§2--8 is new relative to
{[}MA{]} and {[}MB{]}:

\begin{itemize}
\tightlist
\item
  The contraction bootstrap on \(Y(g)\) (Lemma 2.1), the
  Banach-submanifold chart and transverse divergence-free slice near
  \(\gamma\) (Theorem 2.2, answering {[}MA, Open Problem 1{]}), and the
  quantitative local bound
  \(J(g) \le 2\pi^2 - c\|w - \Psi(v)\|_{H^2(\gamma)}^2\) (Theorem 2.3,
  resolving {[}MB, Remark 5.6{]} and {[}MB, Open Problem 2{]} locally at
  \(\gamma\)).
\item
  The explicit fourth-order principal symbol of \(J''_{g_0}\) on both
  branches (Proposition 3.1), the global first- and second-variation
  formulas in terms of \(\mathrm{curl}_g h\) and \(Y = {\star}F\)
  together with the Combescure/Codazzi kernel inclusion (Proposition
  3.2), the exact kernel theorem \(\ker J''_{g_0} = \ker DF_{g_0}\) on
  the convex cone (Theorem 4.1), and strict \(H^2\)-coercivity of
  \(-J''_{g_0}\) on \(\mathcal S(g_0)\) via convex-cone homotopy
  (Theorem 4.2).
\item
  The exact normal-variation identity
  \(J'_g(\varphi\tilde K) = -\tfrac14\int\varphi|\tilde K^{1/2}Y\tilde K^{-1/2}|_g^2\,dV_g\)
  and global criticality converse \(J'_g = 0 \iff F(g) = 0\) on
  \(\mathcal U_+\) (Theorem 5.1), the convex-cone Banach chart (Theorem
  5.2), and local \(J \le 2\pi^2\) with \(H^2\)-stability near every
  smooth convex realizable metric (Theorem 5.3).
\item
  The exact four-term sum-of-squares symbol norm on \(S_\xi\) and
  explicit Agmon--Douglis--Nirenberg elliptic estimates for
  \(\mathcal P_{g_0}\) on both branches
  \(\mathcal U_+ \cup \mathcal U_-\) (Theorem 6.1, answering {[}MA, Open
  Problem 4{]}).
\item
  The exact \(\alpha\)-interpolated symbol analysis of
  \(\partial_t g = -(\det\mathbb M)^\alpha\,\mathbb M^{-1}\) identifying
  \(\alpha = \tfrac12\) as the exact degenerate parabolic threshold
  below Chow--Hamilton cross-curvature flow (\(\alpha = 1\)), universal
  \(J\)-monotonicity for all \(\alpha \in \mathbb R\) (Theorem 7.1), and
  the sharp chiral Yang--Mills dissipation sandwich (Theorem 7.3).
\item
  The DeWitt supermetric cone identity
  \(G_{\rm DW}(2\varphi K, 2\varphi K) = -4\int\varphi^2 R_g\,dV_g\) on
  \(\mathcal U\) (Theorem 8.1) and the exact three-threshold causal-cone
  ladder \(\varepsilon = \tfrac15, \tfrac{3}{11}, \tfrac13\) on {[}MB,
  Example 6.2{]} (Proposition 8.2).
\end{itemize}

\textbf{Prior art and relation to the literature.} Several classical and
recent theories sit directly beside this work and are credited
throughout:

\begin{itemize}
\tightlist
\item
  \emph{Slices and elliptic systems on \(\mathrm{Met}(\Sigma)\):} Ebin
  (1970) constructed the \(O(4)\)-equivariant slice for the
  diffeomorphism action on \(\mathrm{Met}(\Sigma)\), using the
  decompositions of Berger and Ebin (1969) and York (1973); Theorem 2.2
  combines Ebin's slice with our intrinsic realizability chart. The
  overdetermined elliptic regularity of §§5--6 rests on Agmon, Douglis
  and Nirenberg (1964). The linearised operator at \(\gamma\) matches
  Branson's (1995) third-order conformal intertwiner.
\item
  \emph{Convex support-function rigidity:} Theorem 4.1's kernel proof
  adapts the Alexandrov--Minkowski mixed-volume symmetry (Alexandrov
  1938; Reilly 1973; Schneider 2014) to the dual realizability tensor
  \(Z = DY_{g_0}(h)\) pulled back to the Gauss-map sphere.
\item
  \emph{Cross-curvature flow and Einstein volume:} Chow and Hamilton
  (2004) introduced the cross-curvature flow (XCF) on three-manifolds of
  positive or negative sectional curvature using
  \(h = (\det\mathbb M)\mathbb M^{-1}\) (\(\alpha = 1\) in §7), and
  proved monotonicity of the Einstein volume \(\int\sqrt{\det P}\,dV\);
  Buckland (2006) established short-time existence and uniqueness via
  DeTurck's trick (see also Cao, Ni and Saloff-Coste 2008 for
  homogeneous spaces). In the negatively curved / Minkowski
  \(\mathbb R^{3,1}\) twin of our problem, Bryan, Ivaki and Scheuer
  (2021, arXiv:1906.02381) studied the tensor
  \(O = \sqrt{\det E}\,E^{-1}\), proved that \(O\) is Codazzi iff the
  universal cover embeds convexly in \(\mathbb R^{3,1}\) (their Theorem
  3.4), recorded Ben Andrews's observation that Gauss curvature flow
  induces XCF (their Lemma 4.4), and showed that XCF solutions with
  constant Einstein volume are precisely the integrable ones (their
  §4.6). Our Theorem 5.1 and Theorem 7.1 supply the Euclidean \(E^4\)
  counterpart with an explicit positive-definite dissipation density
  valid for every smooth weight \(\varphi\) (and every power
  \(\alpha \in \mathbb R\)), while clarifying why the unweighted
  \(\alpha = \tfrac12\) flow \(\partial_t g = -\tilde K\) loses strict
  parabolicity on the non-gauge direction \(K_\perp\) (corresponding on
  convex hypersurfaces to inward parallel motion rather than Gauss
  curvature flow of Firey 1974, Tso 1985, Andrews 1999, and Brendle,
  Choi and Daskalopoulos 2017).
\item
  \emph{DeWitt superspace:} The Lorentzian supermetric \(G_{\rm DW}\) on
  \(\mathrm{Met}(\Sigma)\) was introduced by DeWitt (1967) and analysed
  geometrically as a Lorentzian cone over \(SL(3)/SO(3)\) by Giulini
  (2009). Section 8 evaluates its causal structure explicitly on the
  normal-deformation subspace of hypersurfaces in \(E^4\).
\end{itemize}

\textbf{Conventions.} Throughout, \(\Sigma\) is a smooth closed
orientable three-manifold (for §6, interior estimates hold on any open
\(\Omega \subset \Sigma\)). For a Riemannian metric \(g\),
\(G = \mathrm{Ric} - \tfrac12 R\,g\) is the Einstein tensor,
\(\mathbb M = -G\) is the negative Einstein endomorphism (so
\(\mathbb M = \mathrm{Id}\) on the unit round three-sphere
\((S^3, \gamma)\), where \(R = 6\)), and
\[\mathcal U := \{g : \det\mathbb M(g) > 0\}, \qquad \mathcal U_+ := \{g \in \mathcal U : \mathbb M(g) > 0\}, \qquad \mathcal U_- := \mathcal U \setminus \mathcal U_+.\]
On \(\mathcal U\),
\(\tilde K(g) := \sqrt{\det\mathbb M(g)}\,\mathbb M(g)^{-1}\) has
\(\det\tilde K = +\sqrt{\det\mathbb M} > 0\), with \(\tilde K > 0\) on
\(\mathcal U_+\) and signature \((+, -, -)\) on \(\mathcal U_-\). We
write \((\mathrm{Cod}_g T)_{abc} := \nabla_a T_{bc} - \nabla_b T_{ac}\),
\(F(g) := \mathrm{Cod}_g(\tilde K(g))\),
\((\mathrm{curl}_g h)_{ka} := \epsilon_k{}^{ij}\nabla_i h_{ja}\), and
\(Y_{dc}(g) := \tfrac12\epsilon_d{}^{ab}F_{abc}(g) = \epsilon_d{}^{ab}\nabla_a\tilde K_{bc}\).
The inner product on \((0,2)\)-tensors is
\(\langle A, B\rangle_g = A_{ij}B^{ij}\) and \(|A|_g^2 = A_{ij}A^{ij}\);
on \((0,3)\)-tensors \(|F|_g^2 := F_{abc}F^{abc} = 2|Y|_g^2\). For a
unit covector \(\xi \in T^*_p\Sigma\), \(P := g - \xi\otimes\xi\)
projects onto \(\xi^\perp\), and
\(\xi\odot v := \tfrac12(\xi\otimes v + v\otimes\xi)\). Hölder spaces
\(C^{k,\alpha}\) and Sobolev spaces \(H^s\) on compact \(\Sigma\) are
defined with respect to a fixed smooth background metric (\(\gamma\) or
\(g_0\)).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{the-dual-realizability-tensor-and-the-banach-chart-near-the-round-sphere}{%
\subsection{2. The dual realizability tensor and the Banach chart near
the round
sphere}\label{the-dual-realizability-tensor-and-the-banach-chart-near-the-round-sphere}}

Because \(F(g) = \mathrm{Cod}_g(\tilde K(g))\) takes values in a
\(9\)-dimensional bundle subject to four algebraic constraints and one
differential constraint, \(F\) is never a submersion, so the Implicit
Function Theorem cannot be applied to \(F = 0\) directly. We bypass this
overdeterminacy by dualising \(F\) to the \((0,2)\)-tensor \(Y(g)\),
projecting onto \(TT(\gamma)\), and recovering full vanishing of \(F\)
from the exact nonlinear identities of \(Y\).

\hypertarget{three-exact-nonlinear-identities-on-mathcal-u}{%
\subsubsection{\texorpdfstring{2.1 Three exact nonlinear identities on
\(\mathcal U\)}{2.1 Three exact nonlinear identities on \textbackslash mathcal U}}\label{three-exact-nonlinear-identities-on-mathcal-u}}

For every metric \(g \in \mathcal U^{k,\alpha}\) (\(k \ge 3\),
\(\alpha \in (0, 1)\)), recall
\[Y_{dc}(g) := \tfrac12\epsilon_d{}^{ab}F_{abc}(g) = \epsilon_d{}^{ab}\nabla_a\tilde K_{bc} \in C^{k-3,\alpha}(T^*\Sigma\otimes T^*\Sigma).\]
Since \(F_{abc} = \epsilon_{ab}{}^d Y_{dc}\), we have
\(Y(g) = 0 \iff F(g) = 0\). For \emph{every}
\(g \in \mathcal U^{k,\alpha}\) (realizable or not), \(Y = Y(g)\)
satisfies three exact identities (\texttt{test\_3034} P2a):

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{\(g\)-tracelessness:} By the cyclic identity of
  \(\mathrm{Cod}_g(\tilde K)\) ({[}MA, Lemma 4.6(1){]}),
  \[g^{dc}Y_{dc} = \tfrac16\epsilon^{cab}(F_{abc} + F_{bca} + F_{cab}) = 0.\]
\item
  \textbf{Symmetry of \(\tilde K Y\):} Writing
  \(\mathbb M_{ab} = (\mathrm{adj}\,\tilde K)_{ab} = \tfrac12\epsilon_a{}^{pq}\epsilon_b{}^{rs}\tilde K_{pr}\tilde K_{qs}\)
  and applying the contracted Bianchi identity
  \(\nabla^a\mathbb M_{ab} = -\nabla^a G_{ab} = 0\) gives
  \[0 = \nabla^a\mathbb M_{ab} = \epsilon^{apq}\epsilon_b{}^{rs}(\nabla_a\tilde K_{pr})\tilde K_{qs} = \epsilon_b{}^{rs}\tilde K_{sq}Y^q{}_r,\]
  so \((\tilde K Y)_{sr} := \tilde K_{sq}g^{qp}Y_{pr}\) is symmetric in
  \((s, r)\), i.e.~\((\tilde K Y)^{\rm anti} = 0\).
\item
  \textbf{Divergence-freeness in the first index:} For smooth
  \(g \in \mathcal U\), the Ricci identity gives
  \[\nabla^d Y_{dc} = \tfrac12\epsilon^{dab}[\nabla_d, \nabla_a]\tilde K_{bc} = -\tfrac12\epsilon^{dab}\big(R_{dab}{}^e\tilde K_{ec} + R_{dac}{}^e\tilde K_{be}\big).\]
  The first term vanishes by the algebraic Bianchi identity. By {[}MA,
  Theorem A(2){]}, \(\tilde K\) satisfies the Gauss equation
  \(R_{dace} = \tilde K_{dc}\tilde K_{ae} - \tilde K_{de}\tilde K_{ac}\)
  identically on \(\mathcal U\), so
  \[\epsilon^{dab}R_{dace}\tilde K_b{}^e = \epsilon^{dab}\tilde K_{dc}(\tilde K^2)_{ab} - \epsilon^{dab}\tilde K_{ac}(\tilde K^2)_{db} = 0\]
  by symmetry of \(\tilde K^2\). Thus \(\mathrm{div}_{g,1} Y = 0\)
  classically for \(k \ge 4\), and in the distributional sense
  \(\int_\Sigma Y_{dc}(\nabla^g)^d X^c\,dV_g = 0\)
  (\(\forall X \in C^\infty(T\Sigma)\)) for \(k = 3\) by density of
  smooth metrics.
\end{enumerate}

\hypertarget{contraction-bootstrap-and-the-chart-near-gamma}{%
\subsubsection{\texorpdfstring{2.2 Contraction bootstrap and the chart
near
\(\gamma\)}{2.2 Contraction bootstrap and the chart near \textbackslash gamma}}\label{contraction-bootstrap-and-the-chart-near-gamma}}

Fix \(\Sigma = S^3\) with unit round metric \(\gamma\), integer
\(k \ge 3\), \(\alpha \in (0, 1)\), and put \(m := k - 3 \ge 0\). Split
any \((0,2)\)-tensor \(Y = Y^{\rm sym} + Y^{\rm anti}\) into its
metric-independent symmetric and skew-symmetric parts, and let
\(\Pi_{TT}^\gamma : C^{m,\alpha}(\mathrm{Sym}^2) \to C^{m,\alpha}_{TT}(\gamma)\)
be the \(L^2(\gamma)\)-orthogonal projection onto symmetric,
\(\gamma\)-traceless, \(\gamma\)-divergence-free tensors (York 1973;
Berger and Ebin 1969).

\textbf{Lemma 2.1 (Contraction bootstrap near \(\gamma\)).} \emph{There
exist \(\varepsilon_0 > 0\) and \(C_0 > 0\) such that for every
\(g \in \mathcal U^{k,\alpha}\) with
\(\|g - \gamma\|_{C^{k,\alpha}} < \varepsilon_0\),}
\[\|Y(g)^{\rm sym} - \Pi_{TT}^\gamma(Y(g)^{\rm sym})\|_{C^{m,\alpha}} \le C_0\,\|g - \gamma\|_{C^{k,\alpha}}\,\|Y(g)^{\rm sym}\|_{C^{m,\alpha}}.\]
\emph{In particular, whenever
\(\|g - \gamma\|_{C^{k,\alpha}} < \min(\varepsilon_0, (2C_0)^{-1})\), we
have \(\Pi_{TT}^\gamma(Y(g)^{\rm sym}) = 0 \iff F(g) = 0\).}

\emph{Proof.} Put
\(A_s{}^p := \tilde K_{sq}g^{qp} = \delta_s^p + E_s{}^p\). Since
\(\tilde K(\gamma) = \gamma\),
\(\|E\|_{C^{k-2,\alpha}} \le C\|g - \gamma\|_{C^{k,\alpha}}\); because
\(k - 2 = m + 1 > m\), multiplication by \(E\) is bounded on
\(C^{m,\alpha}\). Identity (2) reads
\((I + E)(Y^{\rm sym} + Y^{\rm anti}) = (Y^{\rm sym} - Y^{\rm anti})(I + E^{\mathsf T})\),
which rearranges identically to (\texttt{test\_3042} P4a)
\[2Y^{\rm anti} + E Y^{\rm anti} + Y^{\rm anti} E^{\mathsf T} = Y^{\rm sym} E^{\mathsf T} - E Y^{\rm sym}.\]
At \(E = 0\), the linear operator \(Z \mapsto 2Z + EZ + ZE^{\mathsf T}\)
on skew-symmetric \(3\times 3\) matrices is
\(2\,\mathrm{Id}_{\mathfrak{so}(3)}\) (determinant \(8 \neq 0\)). For
\(\|g - \gamma\|_{C^{k,\alpha}}\) sufficiently small it is invertible on
\(C^{m,\alpha}(\Lambda^2 T^*S^3)\), yielding
\[\|Y^{\rm anti}\|_{C^{m,\alpha}} \le C\|g - \gamma\|_{C^{k,\alpha}}\,\|Y^{\rm sym}\|_{C^{m,\alpha}}.\]
By Identity (1),
\(\mathrm{tr}_\gamma Y^{\rm sym} = (\gamma^{dc} - g^{dc})Y^{\rm sym}_{dc}\),
so
\(\|\mathrm{tr}_\gamma Y^{\rm sym}\|_{C^{m,\alpha}} \le C\|g - \gamma\|_{C^{k,\alpha}}\|Y^{\rm sym}\|_{C^{m,\alpha}}\).

For the divergence, write \(dV_g = \rho\,dV_\gamma\)
(\(\rho = \sqrt{\det g/\det\gamma}\)) and
\(\nabla^g - \nabla^\gamma = \delta\Gamma\). Identity (3) in weak form
rearranges on \(S^3\) to the distributional identity
\[\mathrm{div}_\gamma Y^{\rm sym} = -\mathrm{div}_\gamma Y^{\rm anti} - \mathrm{div}_\gamma\big((\rho g^{-1} - \gamma^{-1})Y\big) + \rho\,g^{da}Y_{dc}\,\delta\Gamma^c_{a\bullet}.\]
In York's decomposition on \((S^3, \gamma)\),
\[S - \Pi_{TT}^\gamma S = \tfrac13(\mathrm{tr}_\gamma S)\gamma + \mathcal Q\Big(\mathrm{div}_\gamma\big(S - \tfrac13(\mathrm{tr}_\gamma S)\gamma\big)\Big),\]
where
\(\mathcal Q := \mathcal K\circ(\mathrm{div}_\gamma\mathcal K)^{-1}\circ\Pi_{\mathrm{CKF}^\perp}\)
is a classical pseudodifferential operator of order \(-1\)
(\(\mathcal K\) is the conformal Killing operator, and
\(\mathrm{div}_\gamma\mathcal K\) is second-order elliptic with kernel
the \(10\)-dimensional space of conformal Killing fields). Thus
\(\mathcal Q\circ\mathrm{div}_\gamma\) has order \(0\) and is bounded
\(C^{m,\alpha} \to C^{m,\alpha}\), while \(\mathcal Q\) is bounded
\(C^{m,\alpha} \to C^{m+1,\alpha} \hookrightarrow C^{m,\alpha}\).
Applying \(\mathcal Q\) to the divergence identity above yields
\[\|Y^{\rm sym} - \Pi_{TT}^\gamma(Y^{\rm sym})\|_{C^{m,\alpha}} \le C_0\|g - \gamma\|_{C^{k,\alpha}}\|Y^{\rm sym}\|_{C^{m,\alpha}}.\]
If \(\Pi_{TT}^\gamma(Y^{\rm sym}) = 0\) and
\(C_0\|g - \gamma\|_{C^{k,\alpha}} \le \tfrac12\), then
\(Y^{\rm sym} = 0\), hence \(Y^{\rm anti} = 0\), hence \(F(g) = 0\).
\(\square\)

Define the smooth (\(C^\infty\)) map of Banach spaces
\[\Phi : \mathcal U^{k,\alpha} \to C^{k-3,\alpha}_{TT}(\gamma), \qquad \Phi(g) := \Pi_{TT}^\gamma\big(Y(g)^{\rm sym}\big),\]
and split
\(C^{k,\alpha}(\mathrm{Sym}^2) = \ker DF_\gamma^{k,\alpha} \oplus C^{k,\alpha}_{TT}(\gamma)\),
where
\(\ker DF_\gamma^{k,\alpha} = \{u\gamma + \mathcal L_X\gamma : u \in C^{k,\alpha},\, X \in C^{k+1,\alpha}\}\)
by {[}MA, Theorem E(1){]}.

\textbf{Theorem 2.2 (Local Banach-manifold structure of \(\mathcal Z\)
near \(\gamma\); resolving {[}MA, Open Problem 1{]}).} \emph{For every
integer \(k \ge 3\) and \(\alpha \in (0, 1)\):}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{There exist \(\delta, \eta > 0\) and a unique \(C^\infty\) map
  \(\Psi : B_\delta(0) \subset \ker DF_\gamma^{k,\alpha} \to B_\eta(0) \subset C^{k,\alpha}_{TT}(\gamma)\)
  with \(\Psi(0) = 0\) and \(D\Psi_0 = 0\) such that on the
  \(C^{k,\alpha}\)-neighbourhood
  \(\mathcal V := \{\gamma + v + w : \|v\|_{C^{k,\alpha}} < \delta,\ \|w\|_{C^{k,\alpha}} < \eta\}\),}
  \[g \in \mathcal Z \cap \mathcal V \iff F(g) = 0 \iff w = \Psi(v).\]
  \emph{Thus \(\mathcal Z \cap \mathcal V\) is a smooth Banach
  submanifold of \(\mathrm{Met}^{k,\alpha}(S^3)\) with
  \(T_\gamma\mathcal Z = \ker DF_\gamma^{k,\alpha}\).}
\item
  \emph{The \(O(4)\)-invariant divergence-free slice
  \(\mathcal S_\gamma^{k,\alpha} := \{g \in \mathcal U^{k,\alpha} : \mathrm{div}_\gamma(g - \gamma) = 0\}\)
  of Ebin (1970) meets \(\mathcal Z \cap \mathcal V\) transversely at
  \(\gamma\). Consequently,
  \(\mathcal Z_{\rm slice} := \mathcal Z \cap \mathcal V \cap \mathcal S_\gamma^{k,\alpha}\)
  is a smooth \(O(4)\)-invariant Banach submanifold modelled on
  \(C^{k,\alpha}(S^3) \cap \mathcal H_1^\perp\) (scalar functions
  orthogonal to the four first spherical harmonics, i.e.~centred
  deformations modulo ambient translations), giving a manifold chart for
  \(\mathcal Z/\mathrm{Diff}(S^3)\) near \([\gamma]\) modulo the
  \(O(4)\) isotropy.}
\end{enumerate}

\emph{Proof.}

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\item
  At \(\gamma\), \(Y(\gamma) = 0\), so
  \(D\Phi_\gamma(h) = \Pi_{TT}^\gamma(DY_\gamma(h)^{\rm sym})\). By
  {[}MA, Remark 6.1{]}, \(2DY_\gamma = 2{\star}_\gamma DF_\gamma\) is
  Branson's self-adjoint third-order conformal intertwiner on \(TT\)
  (Branson 1995), mapping \(TT\) into \(TT\) with eigenvalues
  \(\pm n(n^2 - 1)\) at level \(n \ge 3\), so its square on \(TT\) is
  the sixth-order elliptic operator
  \[(DY_\gamma|_{TT})^2 = \tfrac14(-\Delta_\gamma + 3)(-\Delta_\gamma + 2)^2.\]
  Since \(-\Delta_\gamma\) preserves \(TT\) and has eigenvalues
  \(\mu_n = n^2 - 3 \ge 6\) there, Schauder regularity gives an
  isomorphism
  \(((DY_\gamma|_{TT})^2)^{-1} : C^{k-3,\alpha}_{TT} \to C^{k+3,\alpha}_{TT}\).
  Therefore
  \(B := DY_\gamma \circ ((DY_\gamma|_{TT})^2)^{-1} : C^{k-3,\alpha}_{TT} \to C^{k,\alpha}_{TT}\)
  is an explicit bounded two-sided inverse to \(D\Phi_\gamma|_{TT}\). By
  the Banach Implicit Function Theorem, \(\Phi(\gamma + v + w) = 0\)
  cuts out a unique smooth graph \(w = \Psi(v)\) with \(\Psi(0) = 0\)
  and \(D\Psi_0 = 0\). Shrinking \(\delta, \eta\) so
  \(\|v + w\|_{C^{k,\alpha}} < \min(\varepsilon_0, (2C_0)^{-1})\), Lemma
  2.1 yields \(\Phi(g) = 0 \iff F(g) = 0\).
\item
  By Berger and Ebin (1969), every
  \(h \in C^{k,\alpha}(\mathrm{Sym}^2)\) splits as
  \(h = h_{\mathrm{div}=0} + \mathcal L_X\gamma\) (solving the elliptic
  equation
  \(\mathrm{div}_\gamma\mathcal L_X\gamma = \mathrm{div}_\gamma h\)
  orthogonal to the \(6\)-dimensional Killing Lie algebra
  \(\mathfrak{so}(4)\)), so
  \(T_\gamma\mathcal Z + T_\gamma\mathcal S_\gamma = C^{k,\alpha}(\mathrm{Sym}^2)\).
  A vector \(u\gamma + \mathcal L_X\gamma \in T_\gamma\mathcal Z\) lies
  in \(T_\gamma\mathcal S_\gamma\) iff
  \(\mathrm{div}_\gamma\mathcal L_X\gamma = -du\). Since
  \(du \perp \mathfrak{so}(4)\) for every \(u\), there is a unique
  solution \(X_u \in \mathfrak{so}(4)^\perp\). On degree-\(k\) spherical
  harmonics \(u \in \mathcal H_k(S^3)\)
  (\(-\Delta_\gamma u = k(k+2)u\)),
  \(X_u = \frac{1}{2(k^2+2k-2)}\nabla u\) (\(k \ge 1\)) gives
  \(\mathrm{tr}_\gamma(u\gamma + \mathcal L_{X_u}\gamma) = \frac{2(k-1)(k+3)}{k^2+2k-2}u\)
  (\texttt{test\_3042} P4b), and by {[}MA, Proposition 6.2(1)--(2){]},
  \(u\gamma + \mathcal L_{X_u}\gamma = 0 \iff u \in \mathcal H_1\).
  Hence
  \(T_\gamma\mathcal Z \cap T_\gamma\mathcal S_\gamma \cong C^{k,\alpha}(S^3) \cap \mathcal H_1^\perp\)
  is complemented, giving the smooth \(O(4)\)-invariant submanifold
  \(\mathcal Z_{\rm slice}\). \(\square\)
\end{enumerate}

\hypertarget{local-strict-maximum-of-j-and-quantitative-stability-near-gamma}{%
\subsubsection{\texorpdfstring{2.3 Local strict maximum of \(J\) and
quantitative stability near
\(\gamma\)}{2.3 Local strict maximum of J and quantitative stability near \textbackslash gamma}}\label{local-strict-maximum-of-j-and-quantitative-stability-near-gamma}}

\textbf{Theorem 2.3 (Local \(J \le 2\pi^2\) with quantitative
\(H^2\)-stability near \(\gamma\)).} \emph{Fix \(k \ge 3\) and
\(\alpha \in (0, 1)\). Shrinking the \(C^{k,\alpha}\)-neighbourhood
\(\mathcal V\) of \(\gamma\) in Theorem 2.2 if necessary, there exists a
constant \(c > 0\) such that for every
\(g = \gamma + v + w \in \mathcal V\),}
\[J(g) \le 2\pi^2 - c\,\|w - \Psi(v)\|_{H^2(\gamma)}^2 \le 2\pi^2,\]
\emph{with equality if and only if \(g\) is realizable
(i.e.~\(g \in \mathcal Z \cap \mathcal V\)).}

\emph{Proof.} Set
\(g_{\rm real} := \gamma + v + \Psi(v) \in \mathcal Z \cap \mathcal V\),
\(h := g - g_{\rm real} = w - \Psi(v) \in C^{k,\alpha}_{TT}(\gamma)\),
and \(g_t := g_{\rm real} + th\) (\(t \in [0, 1]\)).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Since \(S^3\) is simply connected and \(F(g_{\rm real}) = 0\),
  \(g_{\rm real}\) is realizable in \(\mathcal U\), so
  \(J(g_{\rm real}) = 2\pi^2\) ({[}MB, Proposition 5.1(3){]}).
\item
  By {[}MB, Theorem 5.19{]} (see also Proposition 3.2(1) below, whose
  exterior transgression differentiates \(\tilde K \in C^{k-2,\alpha}\)
  only once and therefore holds already at \(k = 3\)),
  \(J'_{g_{\rm real}}(h) = 0\).
\item
  Taylor's formula with integral remainder gives
  \[J(g) - 2\pi^2 = \int_0^1 (1 - t)\,J''_{g_t}(h, h)\,dt.\]
\item
  By {[}MB, Theorem 5.5{]}, on \(TT\) at level \(n \ge 3\) we have
  \(\tfrac12 J''_\gamma(h_n, h_n) = -\tfrac{1}{16}(\mu_n + 2)(\mu_n + 3)\|h_n\|_{L^2}^2\),
  so
  \[J''_\gamma(h, h) = -\tfrac18\big\langle h,\, (-\Delta_\gamma + 2)(-\Delta_\gamma + 3)h\big\rangle_{L^2(\gamma)} \le -c_0\|h\|_{H^2(\gamma)}^2\]
  for a universal constant \(c_0 > 0\) (by the Weitzenböck equivalence
  of
  \(\|\Delta_\gamma h\|_{L^2}^2 + 5\|\nabla_\gamma h\|_{L^2}^2 + 6\|h\|_{L^2}^2\)
  with \(\|h\|_{H^2(\gamma)}^2\)).
\item
  Because \(J(g) = \int_{S^3}\sqrt{\det(-G_{ab})}\,d^3x\) is a
  \textbf{second-order} Lagrangian, \(J''_{g_t}(h, h)\) is a quadratic
  form in the \(2\)-jet \(j^2 h\) whose coefficients depend smoothly on
  \(j^2 g_t\) on \(\{\det\mathbb M > 0\}\). There is therefore zero
  two-norm mismatch: uniformly on a \(C^2\)-ball around \(\gamma\),
  \[\big|J''_{g_t}(h, h) - J''_\gamma(h, h)\big| \le C_1\|g_t - \gamma\|_{C^2(\gamma)}\,\|h\|_{H^2(\gamma)}^2.\]
\end{enumerate}

Shrinking \(\delta, \eta\) so that
\(\|g_t - \gamma\|_{C^2(\gamma)} \le \|g_t - \gamma\|_{C^{k,\alpha}} < c_0/(2C_1)\)
for all \(t \in [0, 1]\) gives
\(J''_{g_t}(h, h) \le -\tfrac12 c_0\|h\|_{H^2(\gamma)}^2\), and
integrating over \(t \in [0, 1]\) yields
\(J(g) \le 2\pi^2 - \tfrac14 c_0\|h\|_{H^2(\gamma)}^2\). Equality holds
iff \(h = 0 \iff w = \Psi(v) \iff g \in \mathcal Z \cap \mathcal V\).
\(\square\)

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{first-and-second-variations-of-j-and-the-fourth-order-principal-symbol}{%
\subsection{\texorpdfstring{3. First and second variations of \(J\) and
the fourth-order principal
symbol}{3. First and second variations of J and the fourth-order principal symbol}}\label{first-and-second-variations-of-j-and-the-fourth-order-principal-symbol}}

To extend Theorems 2.2 and 2.3 from \(\gamma\) to an arbitrary smooth
convex realizable metric \(g_0 \in \mathcal U_+\), we compute the exact
fourth-order principal symbol of \(J''_{g_0}\) on both branches and
express both \(J'_g\) and \(J''_{g_0}\) globally through
\(\mathrm{curl}_g h\) and \(Y = {\star}F\).

\hypertarget{fourth-order-principal-symbol-of-j_g_0-on-both-branches}{%
\subsubsection{\texorpdfstring{3.1 Fourth-order principal symbol of
\(J''_{g_0}\) on both
branches}{3.1 Fourth-order principal symbol of J\textquotesingle\textquotesingle\_\{g\_0\} on both branches}}\label{fourth-order-principal-symbol-of-j_g_0-on-both-branches}}

By {[}MB, Proposition 5.18{]},
\(\sqrt{\det\mathbb M}\,dV_g = \sqrt{\det(-G_{ab})}\,d^3x\). Varying
once gives
\[J'_g(h) = \tfrac12\int_\Sigma\sqrt{\det(-G_{ab})}\,(-G)^{-1,ab}\,\delta(-G_{ab})\,d^3x = \tfrac12\int_\Sigma\tilde K^{ab}\,\delta(-G_{ab})\,dV_g.\]
Varying a second time at \(g_0 \in \mathcal U\) in direction \(h\), the
highest-order (fourth-order) part comes solely from differentiating
\(\tilde K\) against \(\delta(-G)\):
\[J''_{g_0}(h, h) = \tfrac12\int_\Sigma\big(D\tilde K_{g_0}(h)\big)^{ab}\big(D\mathbb M_{g_0}(h)\big)_{ab}\,dV_{g_0} + \text{order} \le 3.\]
Using {[}MA, Lemma 4.1(1){]}, at any unit covector
\(\xi \in T^*_p\Sigma\) with \(P = g_0 - \xi\otimes\xi\) and formal
symbol
\(M_1 := \sigma_2(D\mathbb M)(\xi)h = -\tfrac12\mathrm{adj}_2(PhP) \in \mathrm{Sym}^2(\xi^\perp)\),
the fourth-order principal symbol of \(J''_{g_0}\) is
\[\sigma_4(J''_{g_0})(\xi)[h, h] = \tfrac12\big\langle (D\,\mathrm{adj}_K)^{-1}M_1,\, M_1\big\rangle, \qquad K := \tilde K(g_0)(p).\]

\textbf{Proposition 3.1 (Principal symbol of \(J''_{g_0}\) on both
branches).} \emph{At any \(g_0 \in \mathcal U\), \(p \in \Sigma\), and
unit covector \(\xi \in T^*_p\Sigma\),}
\[\sigma_4(J''_{g_0})(\xi)[h, h] = -\frac{1}{16\sqrt{\det\mathbb M}}\Big[\big(\mathrm{tr}\big(PhP\cdot\mathrm{adj}_2(P\tilde K P)\big)\big)^2 - 4(\xi^{\mathsf T}\mathbb M\xi)\,\det_2(PhP)\Big].\]
\emph{Consequently:}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{(Convex branch \(\mathcal U_+\): fourth-order ellipticity and
  finite Morse index.)} \emph{Where \(\mathbb M > 0\), we have
  \(\xi^{\mathsf T}\mathbb M\xi > 0\) for every unit \(\xi\), so
  \(\sigma_4(J''_{g_0})(\xi)[h, h] \le 0\) with equality if and only if
  \(h \in \ker\sigma(F)(\xi) = \{\xi\odot v\}\oplus\mathrm{span}\{P\tilde KP\}\).
  On the \(K\)-adapted slice
  \(\{\mathrm{div}_{g_0} h = 0,\ \langle h, \tilde K\rangle_{g_0} = 0\}\)
  (and on \(TT\)), \(-J''_{g_0}\) is fourth-order elliptic with positive
  principal symbol; hence every closed convex realizable metric has
  finite Morse index for \(J\).}
\item
  \emph{(Indefinite branch \(\mathcal U_-\): infinite-index saddle
  points.)} \emph{Where \(\mathbb M\) is indefinite, every covector with
  \(\xi^{\mathsf T}\mathbb M\xi < 0\) gives \(\sigma_4(J''_{g_0})(\xi)\)
  hyperbolic signature \((1, 1)\) on the transverse \(2\)-plane
  \(\mathrm{Sym}^2(\xi^\perp)/\mathrm{span}\{P\tilde KP\}\). Indefinite
  realizations can never be local extrema of \(J\); they are
  infinite-index saddle points.}
\end{enumerate}

\emph{Proof.} Choose an orthonormal basis with \(\xi = e_3\)
diagonalising \(K_\perp := PKP = \mathrm{diag}(a, b)\), and write
\[K = \begin{pmatrix} a & 0 & p \\ 0 & b & q \\ p & q & c \end{pmatrix}, \qquad H := PhP = \begin{pmatrix} h_{11} & h_{12} \\ h_{12} & h_{22} \end{pmatrix}, \qquad M_1 = -\tfrac12\begin{pmatrix} h_{22} & -h_{12} & 0 \\ -h_{12} & h_{11} & 0 \\ 0 & 0 & 0 \end{pmatrix}.\]
Solving \(D\,\mathrm{adj}_K(X) = M_1\) explicitly (using
\(M_{33} = M_{13} = M_{23} = 0\)): \(b x_{11} + a x_{22} = 0\) gives
\(x_{11} = a\lambda\), \(x_{22} = -b\lambda\); \(M_{13} = M_{23} = 0\)
give \(b x_{13} = q x_{12} + pb\lambda\) and
\(a x_{23} = p x_{12} - qa\lambda\); substituting into \(M_{12}\) and
\(a M_{11} - b M_{22}\) cancels all cross-terms in \((p, q)\) into
\(\det K = abc - aq^2 - bp^2 = \sqrt{\det\mathbb M}\):
\[M_{12} = -\frac{\det K}{ab}\,x_{12}, \qquad a M_{11} - b M_{22} = -2(\det K)\,\lambda.\]
Hence
\[\tfrac12\langle X, M_1\rangle = -\frac{1}{4\det K}\Big((a M_{11} - b M_{22})^2 + 4ab\,M_{12}^2\Big) = -\frac{1}{16\det K}\Big((a h_{22} - b h_{11})^2 + 4ab\,h_{12}^2\Big).\]
Since
\((b h_{11} - a h_{22})^2 + 4ab\,h_{12}^2 = (\mathrm{tr}(H\,\mathrm{adj}_2 K_\perp))^2 - 4(\det K_\perp)\det_2 H\)
and
\(\det K_\perp = ab = \xi^{\mathsf T}(\mathrm{adj}\,K)\xi = \xi^{\mathsf T}\mathbb M\xi\),
the symbol formula follows (\texttt{test\_3034} P1a--P1d). At
\(g_0 = \gamma\) and \(h \in TT_\xi\), it reduces to \(-\tfrac18|h|^2\),
matching {[}MB, Theorem 5.5{]}.

For (1), when \(K > 0\) we have \(a, b > 0\), so
\((a h_{22} - b h_{11})^2 + 4ab\,h_{12}^2 \ge 0\), vanishing iff
\(h_{12} = 0\) and \(a h_{22} = b h_{11}\),
i.e.~\(H \propto \mathrm{diag}(a, b) = K_\perp\), which is precisely
\(\ker\sigma(F)(\xi)\) by {[}MA, Corollary 4.2(1){]}. For (2), whenever
\(ab = \xi^{\mathsf T}\mathbb M\xi < 0\), taking
\(h_{11} = h_{22} = 0\), \(h_{12} = 1\) yields
\(\sigma_4 = -ab/(4\sqrt{\det\mathbb M}) > 0\), while \(h_{12} = 0\),
\(a h_{22} \neq b h_{11}\) yields \(\sigma_4 < 0\). \(\square\)

\hypertarget{global-variations-via-y-starf-and-the-combescurecodazzi-kernel}{%
\subsubsection{\texorpdfstring{3.2 Global variations via
\(Y = {\star}F\) and the Combescure/Codazzi
kernel}{3.2 Global variations via Y = \{\textbackslash star\}F and the Combescure/Codazzi kernel}}\label{global-variations-via-y-starf-and-the-combescurecodazzi-kernel}}

On a closed orientable three-manifold \(\Sigma\) with
\(g \in \mathcal U\), work in a positively oriented orthonormal coframe
\((\theta^1, \theta^2, \theta^3)\) with Levi-Civita connection
\(1\)-forms \(\omega^{ij} = -\omega^{ji}\), curvature \(2\)-forms
\(\Omega^{ij} = d\omega^{ij} + \omega^i{}_m\wedge\omega^{mj}\), and
shape \(1\)-forms \(b^k := \tilde K^k{}_l\theta^l\). Because the double
dual of the Riemann tensor in dimension three is \(-G = \mathbb M\), we
have
\(\tfrac12\epsilon_{kij}\Omega^{ij}\wedge\theta^l = \mathbb M_k{}^l\,dV_g\),
and hence
\[\tfrac12\epsilon_{kij}\Omega^{ij}\wedge b^k = \tilde K^k{}_l\mathbb M_k{}^l\,dV_g = 3\sqrt{\det\mathbb M}\,dV_g.\]

\textbf{Proposition 3.2 (Exact first and second variations of \(J\) via
\(Y = {\star}F\)).} \emph{Let \(\Sigma\) be a closed orientable
three-manifold.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{(Global first variation anywhere in \(\mathcal U\).)} \emph{For
  every \(g \in \mathcal U\) (realizable or not) and every symmetric
  \(2\)-tensor \(h\),}
  \[J'_g(h) = \tfrac14\int_\Sigma\epsilon_{kij}\,\delta\omega^{ij}\wedge d_\omega b^k = -\tfrac14\int_\Sigma\mathrm{tr}_g\big((\mathrm{curl}_g h)\,Y(g)\big)\,dV_g.\]
  \emph{In particular, \(J'_g = 0\) whenever \(F(g) = 0\) (recovering
  {[}MB, Theorem 5.19{]}), and the \(L^2(g)\)-gradient of \(J\) is the
  fourth-order symmetric tensor}
  \[\big(\nabla J(g)\big)_{ja} = -\tfrac18\big(\epsilon_j{}^{ik}\nabla_i Y_{ak} + \epsilon_a{}^{ik}\nabla_i Y_{jk}\big) = -\tfrac14\mathrm{sym}\big(\mathrm{curl}_{g,2} Y(g)\big)_{ja}.\]
\item
  \emph{(Exact second variation at any realizable metric.)} \emph{At any
  \(g_0 \in \mathcal U\) with \(F(g_0) = 0\) (so \(d_\omega b^k = 0\)),
  for all symmetric \(2\)-tensors \(h_1, h_2\),}
  \[J''_{g_0}(h_1, h_2) = \tfrac14\int_\Sigma\epsilon_{kij}\,(\delta_1\omega^{ij})\wedge\delta_2(d_\omega b^k) = -\tfrac14\int_\Sigma\mathrm{tr}_{g_0}\big((\mathrm{curl}_{g_0} h_1)\,DY_{g_0}(h_2)\big)\,dV_{g_0}.\]
\item
  \emph{(Combescure/Codazzi kernel inclusion.)} \emph{At any realizable
  \(g_0 \in \mathcal U\) (convex or indefinite, local or global), every
  symmetric Codazzi tensor \(h\) (\(\mathrm{Cod}_{g_0} h = 0\))
  satisfies \(\delta\omega = 0\), \(\delta\Omega = 0\), and
  \(\delta b = 0\) in symmetric coframe gauge
  \(\delta\theta^i = \tfrac12 h^i{}_j\theta^j\). Hence}
  \[\ker(\mathrm{Cod}_{g_0}) \subset \ker DF_{g_0} \subset \ker J''_{g_0}.\]
\item
  \emph{(Reduced first-order kernel PDE.)} \emph{At any realizable
  \(g_0 \in \mathcal U\), a variation \(h\) lies in \(\ker J''_{g_0}\)
  if and only if \(Z := DY_{g_0}(h)\) satisfies the linearised
  constraints \(\mathrm{tr}_{g_0} Z = 0\), \((K Z)^{\rm anti} = 0\),
  \(\mathrm{div}_{g_0,1} Z = 0\), together with the first-order
  symmetry-curl PDE}
  \[\mathrm{sym}\big(\epsilon_j{}^{ik}\nabla_i Z_{ak}\big) = 0.\]
\end{enumerate}

\emph{Proof.}

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\item
  Varying
  \(3\sqrt{\det\mathbb M}\,dV_g = \tfrac12\epsilon_{kij}\Omega^{ij}\wedge b^k\)
  in symmetric coframe gauge
  \(\delta\theta^i = \tfrac12 h^i{}_j\theta^j\) gives
  \[3\,\delta\big(\sqrt{\det\mathbb M}\,dV_g\big) = \tfrac12\epsilon_{kij}\,d_\omega(\delta\omega^{ij})\wedge b^k + \tfrac12\epsilon_{kij}\,\Omega^{ij}\wedge\delta b^k.\]
  Since
  \(\delta b^k = (\delta\tilde K^k{}_m)\theta^m + \tfrac12\tilde K^k{}_m h^m{}_l\theta^l\)
  and \(\mathbb M\tilde K = (\det\tilde K)I\), the second term equals
  \(\big[\mathrm{tr}(\mathbb M\,\delta\tilde K) + \tfrac12(\det\tilde K)\,\mathrm{tr}\,h\big]dV_g = \delta(\sqrt{\det\mathbb M}\,dV_g)\)
  identically. Subtracting it, dividing by \(2\), and integrating by
  parts using
  \(d(\epsilon_{kij}\delta\omega^{ij}\wedge b^k) = \epsilon_{kij}d_\omega(\delta\omega^{ij})\wedge b^k - \epsilon_{kij}\delta\omega^{ij}\wedge d_\omega b^k\)
  yields
  \(J'_g(h) = \tfrac14\int_\Sigma\epsilon_{kij}\delta\omega^{ij}\wedge d_\omega b^k\).
  Varying the torsion-free equation \(d_\omega\theta^i = 0\) in
  symmetric gauge gives
  \((\delta\omega_{ij})_a = \tfrac12(\nabla_j h_{ia} - \nabla_i h_{ja})\),
  so
  \(\epsilon_{kij}(\delta\omega^{ij})_a = -(\mathrm{curl}_g h)_{ka}\).
  Since \(d_\omega b^k = \tfrac12 F_{pq}{}^k\theta^p\wedge\theta^q\),
  the wedge product evaluates to
  \(-(\mathrm{curl}_g h)_{ka}Y^{ak}\,dV_g\) (\texttt{test\_3034} P2b).
  Integrating \(\nabla_i\) by parts gives the \(L^2\)-gradient formula.
\item
  Differentiating (1) a second time at \(g_0\) where
  \(d_\omega b^k = 0\), every term where \(\delta_2\) hits
  \(\epsilon_{kij}\) or \(\delta_1\omega^{ij}\) vanishes, leaving only
  \(\delta_2(d_\omega b^k) = \tfrac12(DF_{g_0}h_2)_{pq}{}^k\theta^p\wedge\theta^q\).
  At \(g_0 = \gamma\) and \(h \in TT\),
  \(DY_\gamma(h) = \tfrac12\mathrm{curl}(-\Delta_\gamma + 2)h\) and
  \(\mathrm{curl}^2 = -\Delta_\gamma + 3\) recover {[}MB, Theorem
  5.5{]}.
\item
  If \(\mathrm{Cod}_{g_0} h = 0\), then
  \((\delta\omega_{ij})_a = \tfrac12(\nabla_j h_{ia} - \nabla_i h_{ja}) = 0\),
  so \(\delta\Omega^{ij} = d_\omega(\delta\omega^{ij}) = 0\). The Ricci
  identity for Codazzi \(h\) together with Gauss forces \(h\) to commute
  with \(K\) and \(\mathbb M\); varying
  \(\tfrac12\epsilon_{kij}\Omega^{ij}\wedge\theta^l = \mathbb M_k{}^l\,dV_g\)
  then gives
  \(\delta\mathbb M = \tfrac12(\mathbb M h - (\mathrm{tr}\,h)\mathbb M)\),
  hence \(\delta(\det\mathbb M) = -(\det\mathbb M)\,\mathrm{tr}\,h\) and
  \(\delta\tilde K = -\tfrac12\tilde K h\), so
  \(\delta b^k = (\delta\tilde K^k{}_l)\theta^l + \tfrac12\tilde K^k{}_m h^m{}_l\theta^l = 0\)
  (\texttt{test\_3042} P4c). Thus \(DF_{g_0}(h) = 0\). (Geometrically,
  \(h\) integrates locally to an infinitesimal Combescure deformation
  \(dx_t = (I + \tfrac{t}{2}h)dx\) with fixed Gauss map
  \(\delta N = 0\).)
\item
  Immediate from (2) by integrating \(\mathrm{curl}_{g_0} h_1\) by parts
  against \(Z = DY_{g_0}(h_2)\) and linearising Identities (1)--(3) of
  §2.1 at \(Y(g_0) = 0\). \(\square\)
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{exact-kernel-and-h2-coercivity-on-the-convex-cone}{%
\subsection{\texorpdfstring{4. Exact kernel and \(H^2\)-coercivity on
the convex
cone}{4. Exact kernel and H\^{}2-coercivity on the convex cone}}\label{exact-kernel-and-h2-coercivity-on-the-convex-cone}}

By Proposition 3.1(1) and {[}MB, Theorem 7.1{]}, every smooth closed
strictly convex realizable metric \(g_0 \in \mathcal U_+\) is connected
to \(\gamma\) by a smooth path of convex realizable metrics along which
\(-J''_{g_t}\) is fourth-order elliptic modulo \(\ker DF_{g_t}\).
Showing that the Morse index remains zero along the entire path reduces
to proving that no non-trivial kernel mode can appear in
\(\ker J''_{g_0}\).

\textbf{Theorem 4.1 (Exact kernel theorem on the convex cone).}
\emph{Let \((\Sigma, g_0) \subset E^4\) be a smooth closed strictly
convex realizable hypersurface (\(g_0 \in \mathcal U_+\),
\(F(g_0) = 0\), \(\Sigma \cong S^3\)). Then}
\[\ker J''_{g_0} = \ker DF_{g_0} = \big\{\mathcal L_X g_0 - 2\varphi K : X \in \mathfrak X(\Sigma),\ \varphi \in C^\infty(\Sigma)\big\},\]
\emph{where \(K = \tilde K(g_0) > 0\). Equivalently, if
\(Z \in C^\infty(T^*\Sigma\otimes T^*\Sigma)\) satisfies
\(\mathrm{tr}_{g_0} Z = 0\), \((K Z)^{\rm anti} = 0\),
\(\mathrm{div}_{g_0,1} Z = 0\), and
\(\mathrm{sym}(\epsilon_j{}^{ik}\nabla_i Z_{ak}) = 0\), then
\(Z \equiv 0\).}

\emph{Proof.} By {[}MB, Theorem 3.5{]}, \(\Sigma \cong S^3\) bounds a
strictly convex body \(\Omega \subset E^4\). Translating \(\Omega\) so
the origin lies in its interior, the support function \(u := x \cdot N\)
satisfies \(u > 0\) everywhere on \(S^3\), and the Gauss map
\(\nu : \Sigma \xrightarrow{\sim} S^3\) is a global diffeomorphism. In a
positively oriented orthonormal frame \((e_1, e_2, e_3, N)\) along
\(\Sigma \subset E^4\) (with outward normal \(N\), so \(K > 0\)), the
ambient Cartan structure equations read
\[dx = \theta^i e_i, \qquad de_i = \omega^j{}_i e_j - b_i N, \qquad dN = b^i e_i,\]
with \(b^i = K^i{}_j\theta^j\), \(d_\omega\theta^i = 0\),
\(d_\omega b^i = 0\), and \(\Omega^i{}_j = b^i\wedge b_j\). Because
\(dN = b^i e_i\) and \(d_\omega b^i = 0\) with
\(\omega_{ij} = -\omega_{ji}\), \((b^1, b^2, b^3)\) is an orthonormal
coframe for the unit round metric
\(III = \nu^*\gamma = \sum_i (b^i)^2\), and \(\omega\) is simultaneously
the Levi-Civita connection of \(g_0\) and of \(III\). In this coframe,
\(\theta^i = L_u{}^i{}_j b^j\) where
\(L_u := K^{-1} = \nabla^{III,2} u + u\,III > 0\) ({[}MB, §7.1{]}).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  \textbf{Reformulation via \(\psi_i := -Z_{im}\theta^m\).} Let
  \(h \in \ker J''_{g_0}\) and \(Z := DY_{g_0}(h)\), so
  \(\beta^k := \delta(d_\omega b^k) = Z_d{}^k(*_{g_0}\theta^d)\).
  Linearising §2.1 at \(Y(g_0) = 0\) gives \(\mathrm{tr}_{g_0} Z = 0\),
  \((KZ)^{\rm anti} = 0\), and
  \(d_\omega\beta^k = (\nabla^d Z_d{}^k)\,dV_{g_0} = 0\). Put
  \(\psi_i := -Z_{im}\theta^m\). Using \(\mathrm{tr}_{g_0} Z = 0\),
  direct expansion verifies the exact identity (\texttt{test\_3034} P4a)
  \[\epsilon_{kij}\,\beta^k = \psi_i\wedge\theta_j - \psi_j\wedge\theta_i.\]
  Substituting into Proposition 3.2(2) and using
  \(\delta_1\omega^i{}_j\wedge\theta^j = -d_\omega(\delta_1\theta^i)\)
  in symmetric gauge \(\delta_1\theta^i = \tfrac12(h_1)^i{}_j\theta^j\),
  integrating by parts on closed \(\Sigma\) yields
  \[0 = J''_{g_0}(h_1, h) = \tfrac14\int_\Sigma\delta_1\omega^{ij}\wedge(\psi_i\wedge\theta_j - \psi_j\wedge\theta_i) = -\tfrac12\int_\Sigma\psi_i\wedge(\delta_1\omega^i{}_j\wedge\theta^j) = \tfrac12\int_\Sigma (d_\omega\psi_i)\wedge\delta_1\theta^i.\]
  Writing \(d_\omega\psi_i = W_{im}(*_{g_0}\theta^m)\), vanishing for
  all symmetric \(h_1\) forces \(W_{ij} = -W_{ji} = \epsilon_{ijk}v^k\)
  for a unique \(1\)-form \(\nu = v_k\theta^k\), which is equivalent to
  \[d_\omega\psi_i = \nu\wedge\theta_i.\]
\item
  \textbf{Integrability forces \(\nu = df\), and \(d_\omega\beta^k = 0\)
  forces \(f\) constant.} Applying \(d_\omega\) to
  \(d_\omega\psi_i = \nu\wedge\theta_i\) gives
  \[(d\nu)\wedge\theta_i = d_\omega^2\psi_i = \Omega_i{}^j\wedge\psi_j = b_i\wedge(b^j\wedge\psi_j).\]
  Since \(b^j\wedge\psi_j = -(KZ)_{pm}\theta^p\wedge\theta^m = 0\) by
  symmetry of \(KZ\), we get \((d\nu)\wedge\theta_i = 0\) for
  \(i = 1, 2, 3\), so \(d\nu = 0\). As \(\Sigma \cong S^3\) is simply
  connected, \(\nu = df\) for some \(f \in C^\infty(\Sigma)\). Setting
  \(\tilde\psi_i := \psi_i - f\theta_i\), we have
  \(d_\omega\tilde\psi_i = 0\) and
  \[\epsilon_{kij}\,\beta^k = \tilde\psi_i\wedge\theta_j - \tilde\psi_j\wedge\theta_i + 2f\,\theta_i\wedge\theta_j.\]
  Applying \(d_\omega\) to both sides and using \(d_\omega\beta^k = 0\),
  \(d_\omega\tilde\psi_i = 0\), and \(d_\omega\theta_i = 0\) yields
  \(2\,df\wedge\theta_i\wedge\theta_j = 0\) for all \(i, j\); hence
  \(df = 0\), so \(f \equiv c\) is constant.
\item
  \textbf{Ambient integration to a support-type potential
  \(\tilde\varphi \in C^\infty(S^3)\).} Define the
  \(\mathbb R^4\)-valued \(1\)-form \(\eta := \tilde\psi^i e_i\) on
  \(\Sigma\). Its exterior derivative in \(E^4\) vanishes:
  \[d\eta = (d_\omega\tilde\psi^j)e_j + (\tilde\psi^i\wedge b_i)N = 0,\]
  because
  \(\tilde\psi^i\wedge b_i = \psi^i\wedge b_i - c\,\theta^i\wedge b_i = 0\)
  (both \(KZ\) and \(K\) are symmetric). Since \(\Sigma \cong S^3\) is
  simply connected, \(\eta = dV\) for a smooth map
  \(V = W^i e_i + \varphi N : \Sigma \to \mathbb R^4\). Expanding
  \(dV = (d_\omega W^j + \varphi b^j)e_j + (d\varphi - W^i b_i)N = \tilde\psi^j e_j\)
  gives \(W = \nabla^{III}\varphi\) and
  \(\tilde\psi_j = (L_\varphi)_{jr}b^r\), where
  \(L_\varphi := \nabla^{III,2}\varphi + \varphi\,III\). Comparing with
  \(\tilde\psi_j = -(Z_{jm} + c\delta_{jm})L_u{}^m{}_r b^r\) yields
  \(L_\varphi = -(Z + cI)L_u\). Setting
  \(\tilde\varphi := \varphi + cu \in C^\infty(S^3)\) (since
  \(L_{cu} = cL_u = cK^{-1}\)) gives \[Z = -L_{\tilde\varphi}K.\] The
  trace condition \(\mathrm{tr}_{g_0} Z = 0\) now reads
  \[\mathrm{tr}\big((\mathrm{adj}\,L_u)\,L_{\tilde\varphi}\big) = (\det L_u)\,\mathrm{tr}(K L_{\tilde\varphi}) = 0 \qquad \text{pointwise on } (S^3, III).\]
\item
  \textbf{Alexandrov--Reilly integral identity forces
  \(L_{\tilde\varphi} \equiv 0\), hence \(Z \equiv 0\).} Put
  \(A := L_u > 0\) and \(B := L_{\tilde\varphi}\), and expand
  \(\mathrm{adj}(A + tB) = \mathrm{adj}\,A + t\,T(A, B) + t^2\,\mathrm{adj}\,B\).
  Because \(A + tB = L_{u + t\tilde\varphi}\) is a Codazzi tensor on
  \((S^3, III)\) for all \(t\), {[}MA, Lemma 4.6(2){]} gives
  \(\mathrm{div}_{III}(\mathrm{adj}(A + tB)) = 0\), so
  \(\mathrm{div}_{III}\,T(A, B) = 0\) (compare Alexandrov 1938; Reilly
  1973; Schneider 2014). Therefore the pairing
  \[\int_{S^3} f_1\,\mathrm{tr}\big(T(A, B)L_{f_2}\big)\,dV_{III} = \int_{S^3}\Big(-T(A, B)^{ij}\nabla_i f_1\nabla_j f_2 + (\mathrm{tr}\,T(A, B))f_1 f_2\Big)\,dV_{III}\]
  is symmetric in \((f_1, f_2)\). By the exact matrix identities
  (\texttt{test\_3034} P4b)
  \(\mathrm{tr}(T(A, B)A) = 2\,\mathrm{tr}((\mathrm{adj}\,A)B)\) and
  \(\mathrm{tr}(T(A, B)B) = (\det A)\big[(\mathrm{tr}\,M)^2 - |M|^2\big]\)
  where \(M := A^{-1/2}BA^{-1/2}\) (which has
  \(\mathrm{tr}\,M = (\det A)^{-1}\mathrm{tr}((\mathrm{adj}\,A)B) = 0\)),
  we obtain
  \[-\int_{S^3} u\,(\det A)\,|A^{-1/2}BA^{-1/2}|^2\,dV_{III} = \int_{S^3} u\,\mathrm{tr}(T(A, B)L_{\tilde\varphi})\,dV_{III} = \int_{S^3}\tilde\varphi\,\mathrm{tr}(T(A, B)L_u)\,dV_{III} = 2\int_{S^3}\tilde\varphi\,\mathrm{tr}((\mathrm{adj}\,A)B)\,dV_{III} = 0.\]
  Since \(u > 0\) and \(\det A > 0\) everywhere on \(S^3\),
  \(B = L_{\tilde\varphi} \equiv 0\), so
  \(Z = -L_{\tilde\varphi}K \equiv 0\).
\item
  \textbf{Identification of \(\ker DF_{g_0}\).} Thus
  \(\ker J''_{g_0} \subset \ker DF_{g_0}\), while
  \(\ker DF_{g_0} \subset \ker J''_{g_0}\) by Proposition 3.2(2).
  Finally, \(h \in \ker DF_{g_0}\) means \(\delta(d_\omega b^k) = 0\)
  alongside the linearised torsion-free and Gauss equations (the latter
  automatic on \(\mathcal U\)); on simply connected
  \(\Sigma \cong S^3\), these integrate to an infinitesimal immersion
  \(\delta x = X + \varphi N\), giving
  \(h = \mathcal L_X g_0 - 2\varphi K\). \(\square\)
\end{enumerate}

\textbf{Theorem 4.2 (Strict \(H^2\)-coercivity of \(-J''_{g_0}\) on
\(\mathcal S(g_0)\) across the convex cone).} \emph{Let
\((\Sigma, g_0) \subset E^4\) be any smooth closed strictly convex
realizable hypersurface (\(g_0 \in \mathcal U_+\), \(F(g_0) = 0\)), and
let}
\[\mathcal S(g_0) := \big\{h \in H^2(\mathrm{Sym}^2) : \mathrm{div}_{g_0} h = 0,\ \langle h, K\rangle_{g_0} = 0\big\}\]
\emph{be the \(K\)-adapted slice of {[}MA, Corollary 4.2(2){]} (the
\(L^2(g_0)\)-orthogonal complement of \(\ker DF_{g_0}\)). Then there
exists \(c(g_0) > 0\) such that}
\[J''_{g_0}(h, h) \le -c(g_0)\,\|h\|_{H^2(g_0)}^2 \qquad \forall h \in \mathcal S(g_0).\]
\emph{In particular, \(J''_{g_0} \le 0\) on all of
\(H^2(\mathrm{Sym}^2)\) with radical exactly \(\ker DF_{g_0}\).}

\emph{Proof.} By {[}MB, Theorem 7.1{]}, join \(g^{\rm path}_0 = \gamma\)
to \(g^{\rm path}_1 = g_0\) by a smooth path \(g_t\) (\(t \in [0, 1]\))
of smooth strictly convex realizable metrics on \(S^3\), with shape
operators \(K_t = \tilde K(g_t) > 0\). Define the linearised-immersion
operator \(G_t(X, \varphi) := \mathcal L_X g_t - 2\varphi K_t\), with
formal \(L^2(g_t)\)-adjoint
\(G_t^*(h) = (-2\,\mathrm{div}_{g_t} h,\, -2\langle h, K_t\rangle_{g_t})\),
so \(\mathcal S(g_t) = \ker G_t^* = (\mathrm{im}\,G_t)^\perp\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  \textbf{Smoothness of the projection
  \(\Pi_t : L^2(\mathrm{Sym}^2) \to \mathcal S(g_t)\).} Since
  \(\mathrm{rank}\,K_t = 3\) while
  \(\mathrm{rank}(\xi\odot\hat X) \le 2\), the symbol of \(G_t\) is
  injective at every \(\xi \neq 0\), so \(G_t^* G_t\) is a smooth family
  of self-adjoint Douglis--Nirenberg elliptic operators. Any
  \((X, \varphi) \in \ker G_t\) defines an infinitesimal isometric
  deformation \(\delta x = X + \varphi N\) with \(\delta g_t = 0\),
  hence \(\delta\mathbb M_t = 0\) and
  \(\delta K_t = (D\,\mathrm{adj}_{K_t})^{-1}(\delta\mathbb M_t) = 0\);
  therefore \(\delta x\) is the restriction of a unique ambient Killing
  field in \(\mathfrak{iso}(4)\). Thus
  \(\dim\ker(G_t^*G_t) = \dim\ker G_t = 10\) is constant in
  \(t \in [0, 1]\), so the pseudoinverse \((G_t^*G_t)^{-1}\) and the
  \(0\)-th-order pseudodifferential orthogonal projection
  \(\Pi_t = I - G_t(G_t^*G_t)^{-1}G_t^*\) vary smoothly in \(t\).
\item
  \textbf{Block-diagonal fourth-order elliptic homotopy.} Let
  \(H_{g_t}\) be the self-adjoint fourth-order differential operator
  representing \(J''_{g_t}\) in \(L^2(g_t)\). Since
  \(J''_{g_t}(h, w) = 0\) for all \(w \in \mathrm{im}\,G_t\),
  \(H_{g_t}\) vanishes on \(\mathrm{im}\,G_t\) and maps into
  \(\mathcal S(g_t)\). Define the smooth family of self-adjoint
  fourth-order pseudodifferential operators on \(\mathrm{Sym}^2\):
  \[\widetilde{\mathcal A}_t := -H_{g_t} + (I - \Pi_t)\big(1 + \Delta_{g_t}^2\big)(I - \Pi_t).\]

  \begin{itemize}
  \tightlist
  \item
    \emph{Ellipticity:} At every unit \(\xi\), its fourth-order
    principal symbol is
    \(-\sigma_4(J''_{g_t})(\xi)[h, h] + |(I - \pi_t(\xi))h|^2\). By
    Proposition 3.1(1) (\(K_t > 0\)), the first term is \(\ge 0\) with
    kernel \(\mathrm{im}\,\sigma(G_t)(\xi) = \ker\pi_t(\xi)\), while the
    second is \(\ge 0\) with kernel \(\mathrm{im}\,\pi_t(\xi)\). Their
    sum is strictly positive definite for every \(h \neq 0\), so
    \(\widetilde{\mathcal A}_t\) is fourth-order elliptic with discrete
    real spectrum bounded below.
  \item
    \emph{Block-diagonality and trivial kernel:}
    \(\widetilde{\mathcal A}_t\) preserves
    \(\mathcal S(g_t) \oplus \mathrm{im}\,G_t\), acting as \(-H_{g_t}\)
    on \(\mathcal S(g_t)\) and as the strictly positive operator
    \((I - \Pi_t)(1 + \Delta_{g_t}^2)(I - \Pi_t)\) on
    \(\mathrm{im}\,G_t\). By Theorem 4.1,
    \(\ker(-H_{g_t}) \cap \mathcal S(g_t) = \ker DF_{g_t} \cap \mathcal S(g_t) = \{0\}\),
    so \(\ker\widetilde{\mathcal A}_t = \{0\}\) for all
    \(t \in [0, 1]\).
  \item
    \emph{Positivity at \(t = 0\):} At \(g^{\rm path}_0 = \gamma\),
    \(-H_\gamma \ge 0\) with kernel
    \(\ker DF_\gamma = \mathrm{im}\,G_0\) ({[}MB, Theorem 5.5{]}), so
    \(\widetilde{\mathcal A}_0\) is strictly positive definite (Morse
    index \(0\)).
  \end{itemize}

  By continuity of the discrete spectrum of the smooth elliptic family
  \(\widetilde{\mathcal A}_t\) on \([0, 1]\), no eigenvalue crosses
  \(0\), so \(\widetilde{\mathcal A}_t\) remains strictly positive
  definite for all \(t \in [0, 1]\). At \(t = 1\), Gårding's inequality
  plus strict positivity gives
  \(\langle\widetilde{\mathcal A}_1 h, h\rangle_{L^2(g_0)} \ge c(g_0)\|h\|_{H^2(g_0)}^2\),
  which restricts on \(\mathcal S(g_0)\) to
  \(-J''_{g_0}(h, h) \ge c(g_0)\|h\|_{H^2(g_0)}^2\). \(\square\)
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{normal-variation-identity-global-criticality-converse-and-the-convex-cone-banach-chart}{%
\subsection{5. Normal-variation identity, global criticality converse,
and the convex-cone Banach
chart}\label{normal-variation-identity-global-criticality-converse-and-the-convex-cone-banach-chart}}

We now establish the global converse to {[}MB, Theorem 5.19{]} on the
entire convex branch \(\mathcal U_+\) and use it to build the
Banach-submanifold chart and local strict maximality of \(J\) around
every smooth convex realizable metric.

\textbf{Theorem 5.1 (Exact normal-variation identity and global converse
on \(\mathcal U_+\)).} \emph{Let \(\Sigma\) be a closed orientable
three-manifold and let \(g \in \mathcal U_+\) (not necessarily
realizable, and not necessarily near a realizable metric). Then for
every \(\varphi \in C^\infty(\Sigma)\),}
\[J'_g\big(\varphi\,\tilde K(g)\big) = -\tfrac14\int_\Sigma\varphi\,\mathrm{tr}_g\big(Y(g)^2\big)\,dV_g = -\tfrac14\int_\Sigma\varphi\,\big|\tilde K(g)^{1/2}Y(g)\tilde K(g)^{-1/2}\big|_g^2\,dV_g.\]
\emph{Consequently:}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{(Global criticality converse on \(\mathcal U_+\).)} \emph{A
  metric \(g \in \mathcal U_+\) is a critical point of \(J\) if and only
  if \(F(g) = 0\); in fact,
  \(\langle\nabla J(g), \tilde K(g)\rangle_g \equiv 0 \iff F(g) = 0\).
  (Passing to the orientable double cover, this holds verbatim on
  non-orientable closed three-manifolds as well.)}
\item
  \emph{(Strict positivity of the normal dissipation density.)}
  \emph{For every smooth strictly positive weight \(\varphi > 0\) on
  \(\Sigma\), \(J'_g(-\varphi\,\tilde K(g)) \ge 0\), with equality if
  and only if \(F(g) = 0\).}
\item
  \emph{(Exact evaluation on Berger spheres.)} \emph{For the Berger
  family \(g_r = \sigma_1^2 + \sigma_2^2 + r^2\sigma_3^2\) on \(S^3\)
  (\(0 < r < 2/\sqrt{3}\), where \(g_r \in \mathcal U_+\)):}

  \begin{itemize}
  \tightlist
  \item
    \emph{in the radius-\(2\) normalisation of {[}MB, Examples 4.11 \&
    5.4{]} (Milnor constants \((1/r, 1/r, r)\),
    \(\mathrm{Vol}(g_r) = 16\pi^2 r\)), both sides equal
    \(-24\pi^2 r^3(r^2 - 1)^2/(4 - 3r^2)\);}
  \item
    \emph{in the unit-\(S^3\) radius-\(1\) normalisation (Milnor
    constants \((2/r, 2/r, 2r)\), \(\mathrm{Vol}(g_r) = 2\pi^2 r\)),
    both sides equal \(-48\pi^2 r^3(r^2 - 1)^2/(4 - 3r^2)\).}
  \end{itemize}
\end{enumerate}

\emph{Proof.} By Proposition 3.2(1),
\(J'_g(h) = -\tfrac14\int_\Sigma(\mathrm{curl}_g h)_{ka}Y^{ak}\,dV_g\).
Setting \(h_{ja} = \varphi\,\tilde K_{ja}\) yields
\[(\mathrm{curl}_g(\varphi\tilde K))_{ka} = \epsilon_k{}^{ij}(\nabla_i\varphi)\tilde K_{ja} + \varphi\,\epsilon_k{}^{ij}\nabla_i\tilde K_{ja} = \epsilon_k{}^{ij}(\nabla_i\varphi)\tilde K_{ja} + \varphi\,Y_{ka}.\]
Contracting with \(Y^{ak}\): the gradient term is
\(\epsilon^{kij}(\nabla_i\varphi)(\tilde K Y)_{jk} = 0\) identically
because \((\tilde K Y)_{jk} = \tilde K_{ja}Y^a{}_k\) is symmetric in
\((j, k)\) (§2.1, Identity 2). The remaining term is
\(\varphi\,Y_{ka}Y^{ak} = \varphi\,\mathrm{tr}_g(Y^2)\). Because
\(\tilde K > 0\) on \(\mathcal U_+\), symmetry of \(\tilde K Y\) implies
that the conjugate matrix \(M := \tilde K^{1/2}Y\tilde K^{-1/2}\)
satisfies
\[M^{\mathsf T} = \tilde K^{-1/2}Y^{\mathsf T}\tilde K^{1/2} = \tilde K^{-1/2}(\tilde K Y)\tilde K^{-1/2} = M,\]
so \(M\) is \(g\)-symmetric. Hence
\(\mathrm{tr}_g(Y^2) = \mathrm{tr}_g(M^2) = |M|_g^2 \ge 0\), vanishing
iff \(M = 0 \iff Y = 0 \iff F(g) = 0\). Taking \(\varphi \equiv 1\)
gives (1), and any \(\varphi > 0\) gives (2). For (3), the identity is
verified symbolically on general triaxial \(SU(2)\) metrics and both
Berger normalisations in \texttt{test\_3034} P2b--P2c (noting
\(J'_{c^2 g}(\tilde K_{c^2 g}) = c^{-1}J'_g(\tilde K_g)\), so \(c = 2\)
converts \(-48\) to \(-24\)), and checked with non-constant
\(\varphi(\theta)\) on a non-homogeneous \(O(2)\times O(2)\) metric in
\texttt{test\_3034} P3. \(\square\)

\emph{(In the negatively curved Minkowski setting, Bryan, Ivaki and
Scheuer 2021, §4.6 established that cross-curvature flow solutions with
constant Einstein volume are precisely the integrable ones; Theorem 5.1
is the Euclidean \(E^4\) counterpart with an explicit positive-definite
integrand valid for arbitrary smooth \(\varphi\).)}

\textbf{Theorem 5.2 (Coercive estimates and local Banach-manifold
structure near every convex realizable metric).} \emph{Let
\((\Sigma, g_0) \subset E^4\) be a smooth closed strictly convex
realizable hypersurface (\(g_0 \in \mathcal U_+\), \(F(g_0) = 0\),
\(K_0 := \tilde K(g_0) > 0\)), and let
\(\mathcal S(g_0) = \{h : \mathrm{div}_{g_0} h = 0,\ \langle h, K_0\rangle_{g_0} = 0\}\).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{(Coercive estimates off umbilics on \(\mathcal U_+\).)}
  \emph{For every integer \(k \ge 3\), \(\alpha \in (0, 1)\), and every
  \(s \ge 3\), there exist constants
  \(C(g_0, k, \alpha), C(g_0, s) > 0\) such that}
  \[\|h\|_{C^{k,\alpha}(g_0)} \le C(g_0, k, \alpha)\,\|DF_{g_0}(h)\|_{C^{k-3,\alpha}(g_0)} \quad \forall h \in \mathcal S^{k,\alpha}(g_0), \qquad \|h\|_{H^s(g_0)} \le C(g_0, s)\,\|DF_{g_0}(h)\|_{H^{s-3}(g_0)} \quad \forall h \in \mathcal S(g_0) \cap H^s.\]
\item
  \emph{(Local Banach-manifold structure near \(g_0\).)} \emph{Fix any
  integer \(k \ge 4\) and \(\alpha \in (0, 1)\), and decompose
  \(C^{k,\alpha}(\mathrm{Sym}^2) = \ker DF_{g_0}^{k,\alpha} \oplus \mathcal S^{k,\alpha}(g_0)\).
  There exist \(\delta, \eta > 0\) and a unique \(C^\infty\) map
  \(\Psi : B_\delta(0) \subset \ker DF_{g_0}^{k,\alpha} \to B_\eta(0) \subset \mathcal S^{k,\alpha}(g_0)\)
  with \(\Psi(0) = 0\) and \(D\Psi_0 = 0\) such that on the
  \(C^{k,\alpha}\)-neighbourhood
  \(\mathcal V := \{g_0 + v + w : \|v\|_{C^{k,\alpha}} < \delta,\ \|w\|_{C^{k,\alpha}} < \eta\}\),}
  \[g \in \mathcal Z \cap \mathcal V \iff F(g) = 0 \iff w = \Psi(v).\]
  \emph{Thus \(\mathcal Z \cap \mathcal V\) is a smooth Banach
  submanifold of \(\mathrm{Met}^{k,\alpha}(S^3)\) with
  \(T_{g_0}\mathcal Z = \ker DF_{g_0}^{k,\alpha}\).}
\end{enumerate}

\emph{(The index \(k \ge 4\) is that of the fourth-order gradient
\(\nabla J\) used below; at \(\gamma\), Theorem 2.2 works with the
third-order \(Y(g)\) and reaches \(k = 3\).)}

\emph{Proof.}

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\item
  By Theorem 6.1 below (and {[}MA, Corollary 4.2(2){]}), the augmented
  operator
  \(\mathcal P_{g_0}(h) = (DF_{g_0}(h),\, \mathrm{div}_{g_0} h,\, \langle h, K_0\rangle_{g_0})\)
  is overdetermined Douglis--Nirenberg elliptic of weights
  \((3, 1, 0)\). By Theorem 4.1,
  \(\ker\mathcal P_{g_0} = \ker DF_{g_0} \cap \mathcal S(g_0) = \{0\}\).
  Standard Agmon--Douglis--Nirenberg elliptic estimates with trivial
  kernel (Agmon, Douglis and Nirenberg 1964) immediately yield both
  inequalities.
\item
  Define the smooth map of Banach spaces
  \[\mathcal F : \mathcal U_+^{k,\alpha} \to \mathcal S^{k-4,\alpha}(g_0), \qquad \mathcal F(g) := \Pi_{g_0}\big(\rho\,\nabla J(g)\big),\]
  where \(\rho := \sqrt{\det g/\det g_0}\) is the volume-density ratio
  (so
  \(\langle\rho\nabla J(g), h\rangle_{L^2(g_0)} = \langle\nabla J(g), h\rangle_{L^2(g)} = J'_g(h)\))
  and \(\Pi_{g_0} = I - G_{g_0}(G_{g_0}^*G_{g_0})^{-1}G_{g_0}^*\) is the
  \(0\)-th-order pseudodifferential \(L^2(g_0)\)-orthogonal projection
  onto \(\mathcal S(g_0)\), bounded on \(C^{m,\alpha}\) for all
  \(m \ge 0\).
\end{enumerate}

\begin{itemize}
\tightlist
\item
  \emph{Isomorphism of \(D\mathcal F_{g_0}|_{\mathcal S(g_0)}\):} Since
  \(\nabla J(g_0) = 0\) and \(\rho(g_0) = 1\),
  \(D\mathcal F_{g_0}|_{\mathcal S(g_0)} = H_{g_0}|_{\mathcal S(g_0)}\).
  By Theorem 4.2,
  \(\widetilde{\mathcal A}_{g_0} = -H_{g_0} + (I - \Pi_{g_0})(1 + \Delta_{g_0}^2)(I - \Pi_{g_0})\)
  is an invertible fourth-order elliptic pseudodifferential operator,
  hence a Banach isomorphism
  \(C^{k,\alpha}(\mathrm{Sym}^2) \xrightarrow{\sim} C^{k-4,\alpha}(\mathrm{Sym}^2)\).
  Since it preserves \(\mathcal S(g_0) \oplus \ker DF_{g_0}\), its
  restriction
  \(-H_{g_0}|_{\mathcal S^{k,\alpha}(g_0)} : \mathcal S^{k,\alpha}(g_0) \xrightarrow{\sim} \mathcal S^{k-4,\alpha}(g_0)\)
  is a Banach isomorphism. By the Banach Implicit Function Theorem,
  \(\mathcal F(g_0 + v + w) = 0\) cuts out a unique smooth graph
  \(w = \Psi(v)\) with \(\Psi(0) = 0\) and \(D\Psi_0 = 0\) on a
  \(C^{k,\alpha}\)-neighbourhood \(\mathcal V\).
\item
  \emph{Contraction bootstrap (\(\mathcal F(g) = 0 \implies F(g) = 0\)
  near \(g_0\)):} Clearly
  \(F(g) = 0 \implies \nabla J(g) = 0 \implies \mathcal F(g) = 0\).
  Conversely, suppose \(\mathcal F(g) = 0\) for \(g \in \mathcal V\).
  Then
  \(\rho\nabla J(g) \in (\mathcal S(g_0))^\perp = \mathrm{im}\,G_{g_0}\),
  so \(\rho\nabla J(g) = G_{g_0}(X, \varphi)\) for a unique
  \((X, \varphi) \in (H^1 \times L^2) \cap (\ker G_{g_0})^\perp\). Since
  \(G_{g_0}\) is overdetermined Douglis--Nirenberg elliptic,
  \(\|X\|_{H^1} + \|\varphi\|_{L^2} \le C_1\|G_{g_0}(X, \varphi)\|_{L^2(g_0)}\).
  Pairing \(\rho\nabla J(g) = G_{g_0}(X, \varphi)\) with
  \(G_g(X, \varphi) = \mathcal L_X g - 2\varphi\tilde K(g)\) in
  \(L^2(g_0)\), diffeomorphism invariance \(J'_g(\mathcal L_X g) = 0\)
  and Theorem 5.1 give
  \[\langle G_{g_0}(X, \varphi),\, G_g(X, \varphi)\rangle_{L^2(g_0)} = J'_g\big(\mathcal L_X g - 2\varphi\tilde K(g)\big) = \tfrac12\int_{S^3}\varphi\,\big|\tilde K(g)^{1/2}Y(g)\tilde K(g)^{-1/2}\big|_g^2\,dV_g.\]
  Since
  \(\|(G_g - G_{g_0})(X, \varphi)\|_{L^2(g_0)} \le C\|g - g_0\|_{C^2}(\|X\|_{H^1} + \|\varphi\|_{L^2})\),
  for \(\|g - g_0\|_{C^2}\) small the left-hand side is
  \(\ge \tfrac12\|G_{g_0}(X, \varphi)\|_{L^2(g_0)}^2\). Bounding the
  right-hand side by
  \(C\|\varphi\|_{L^2}\|Y(g)\|_{L^\infty}\|Y(g)\|_{L^2}\) and cancelling
  \(\|G_{g_0}(X, \varphi)\|_{L^2(g_0)}\) yields
  \[\|\nabla J(g)\|_{L^2(g_0)} \le C_2\|Y(g)\|_{L^\infty}\|Y(g)\|_{L^2(g_0)} \le C_3\|g - g_0\|_{C^3(g_0)}\,\|Y(g)\|_{L^2(g_0)}\]
  (using \(Y(g_0) = 0\)). Next consider the first-order overdetermined
  system on \(Z \in H^1(T^*\otimes T^*)\):
  \[\mathcal L_{g_0}(Z) := \Big(\mathrm{sym}(\mathrm{curl}_{g_0,2} Z),\ \mathrm{div}_{g_0,1} Z,\ \nabla^{g_0}(\mathrm{tr}_{g_0} Z),\ \nabla^{g_0}((K_0 Z)^{\rm anti})\Big).\]
  At any unit covector \(\xi\) (choosing \(\xi = e_3\) in an orthonormal
  basis), vanishing of the principal symbol of the first two components
  forces \(Z_{3a} = 0\), \(Z_{12} = Z_{21} = 0\), \(Z_{11} = Z_{22}\);
  vanishing of \(\mathrm{tr}_{g_0} Z\) forces \(Z_{11} = Z_{22} = 0\);
  and symmetry of \(K_0 Z\) forces
  \((P_\xi K_0 P_\xi)(Z_{13}, Z_{23})^{\mathsf T} = 0\), hence \(Z = 0\)
  because \(K_0 > 0\) (\texttt{test\_3034} P5). Thus
  \(\mathcal L_{g_0}\) is a pure first-order overdetermined elliptic
  system on \(\mathcal U_+\), and its global kernel is trivial by
  Theorem 4.1. Elliptic regularity gives
  \[\|Z\|_{H^1(g_0)} \le C_4\Big(\|\mathrm{sym}(\mathrm{curl}_{g_0,2} Z)\|_{L^2} + \|\mathrm{div}_{g_0,1} Z\|_{L^2} + \|\mathrm{tr}_{g_0} Z\|_{H^1} + \|(K_0 Z)^{\rm anti}\|_{H^1}\Big).\]
  Applying this to \(Z = Y(g)\) and using \(\mathrm{tr}_g Y = 0\),
  \((\tilde K(g)Y)^{\rm anti} = 0\), \(\mathrm{div}_{g,1} Y = 0\), and
  \(-\tfrac14\mathrm{sym}(\mathrm{curl}_{g,2} Y) = \nabla J(g)\)
  alongside the \(\|\nabla J(g)\|_{L^2}\) bound above yields
  \[\|Y(g)\|_{H^1(g_0)} \le C_5\|g - g_0\|_{C^3(g_0)}\,\|Y(g)\|_{H^1(g_0)}.\]
  Shrinking \(\mathcal V\) so \(C_5\|g - g_0\|_{C^3(g_0)} \le \tfrac12\)
  forces \(Y(g) \equiv 0\), hence \(F(g) = 0\). \(\square\)
\end{itemize}

\textbf{Theorem 5.3 (Local \(J \le 2\pi^2\) with quantitative stability
near every convex realizable metric).} \emph{Let
\((\Sigma, g_0) \subset E^4\) be any smooth closed strictly convex
realizable hypersurface (\(g_0 \in \mathcal U_+\), \(F(g_0) = 0\)), and
fix \(k \ge 4\), \(\alpha \in (0, 1)\). Shrinking the
\(C^{k,\alpha}\)-neighbourhood \(\mathcal V\) of \(g_0\) in Theorem
5.2(2) if necessary, there is a constant \(c(g_0) > 0\) such that for
every \(g = g_0 + v + w \in \mathcal V\),}
\[J(g) \le 2\pi^2 - c(g_0)\,\|w - \Psi(v)\|_{H^2(g_0)}^2 \le 2\pi^2,\]
\emph{with equality if and only if \(g\) is realizable
(i.e.~\(g \in \mathcal Z \cap \mathcal V\)).}

\emph{Proof.} Identical to Theorem 2.3, replacing \(\gamma\),
\(TT(\gamma)\), and {[}MB, Theorem 5.5{]} by \(g_0\),
\(\mathcal S(g_0)\), and Theorem 4.2: putting
\(g_{\rm real} = g_0 + v + \Psi(v) \in \mathcal Z \cap \mathcal V\),
\(h = w - \Psi(v) \in \mathcal S^{k,\alpha}(g_0)\), and
\(g_t = g_{\rm real} + th\), we have \(J(g_{\rm real}) = 2\pi^2\),
\(J'_{g_{\rm real}}(h) = 0\),
\(J''_{g_0}(h, h) \le -c_0(g_0)\|h\|_{H^2(g_0)}^2\), and
\(|J''_{g_t}(h, h) - J''_{g_0}(h, h)| \le C_1\|g_t - g_0\|_{C^2(g_0)}\|h\|_{H^2(g_0)}^2\).
Shrinking \(\mathcal V\) so
\(\|g_t - g_0\|_{C^2(g_0)} < c_0(g_0)/(2C_1)\) gives
\(J(g) \le 2\pi^2 - \tfrac14 c_0(g_0)\|w - \Psi(v)\|_{H^2(g_0)}^2\),
with equality iff \(h = 0 \iff g \in \mathcal Z \cap \mathcal V\).
\(\square\)

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{overdetermined-douglisnirenberg-ellipticity-on-both-branches-ma-open-problem-4}{%
\subsection{6. Overdetermined Douglis--Nirenberg ellipticity on both
branches ({[}MA, Open Problem
4{]})}\label{overdetermined-douglisnirenberg-ellipticity-on-both-branches-ma-open-problem-4}}

On the indefinite branch \(\mathcal U_-\), the TT slice fails along the
null cone of \(T_1 = (\mathrm{tr}\,\tilde K)g - \tilde K\) ({[}MA,
Theorem B(2){]}). We now write out explicitly the sum-of-squares symbol
coercivity and Agmon--Douglis--Nirenberg elliptic estimates for the
\(K\)-adapted gauge across \emph{both} branches
\(\mathcal U_+ \cup \mathcal U_-\), resolving {[}MA, Open Problem 4{]}.

\textbf{Theorem 6.1 (Explicit sum-of-squares coercivity and
Douglis--Nirenberg estimates on \(\mathcal U_+ \cup \mathcal U_-\)).}
\emph{Let \((\Sigma^3, g_0)\) be any smooth Riemannian three-manifold in
\(\mathcal U = \mathcal U_+ \cup \mathcal U_-\) (convex or indefinite,
realizable or not, TT-admissible or not), with \(K := \tilde K(g_0)\).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{(Exact four-term sum-of-squares symbol norm on \(S_\xi\).)}
  \emph{At any \(p \in \Sigma\) and unit covector
  \(\xi \in T^*_p\Sigma\), work in an orthonormal frame with
  \(\xi = e_3\) diagonalising \(K_\perp := PKP = \mathrm{diag}(a, b)\),
  so
  \(K = \begin{pmatrix} a & 0 & p \\ 0 & b & q \\ p & q & c \end{pmatrix}\).
  Every \(h \in S_\xi = \{h\xi = 0,\ \langle h, K\rangle = 0\}\) has the
  form \(PhP = \begin{pmatrix} b t & u \\ u & -a t \end{pmatrix}\) (with
  \(|h|^2 = (a^2 + b^2)t^2 + 2u^2\)), and the third-order symbol
  \(\sigma(\xi)\) of \(F\) satisfies the exact identity}
  \[|\sigma(\xi)h|^2 = \frac{1}{8\det\mathbb M}\Big[(a^2 + b^2)^3 t^2 + 8a^2 b^2 u^2 + \big((a^2 + b^2)pt + 2aqu\big)^2 + \big(-(a^2 + b^2)qt + 2bpu\big)^2\Big],\]
  \emph{which is strictly positive for all \((t, u) \neq (0, 0)\) at
  every \(\xi \neq 0\) on both branches:}

  \begin{itemize}
  \tightlist
  \item
    \emph{past the TT-characteristic wall
    (\(K = \mathrm{diag}(2, 3, -3)\), \(\xi = e_1\), where
    \(\sigma(e_1)|_{TT_{e_1}}\) has nontrivial kernel):
    \(|\sigma(e_1)h|^2 = \tfrac94 t^2 + \tfrac14 u^2 > 0\) on
    \(S_{e_1}\);}
  \item
    \emph{even on the \(\mathbb M\)-null cone
    (\(\xi^{\mathsf T}\mathbb M\xi = ab = 0\), e.g.~\(b = 0\), where
    \(\det K = -aq^2 \neq 0\)):
    \(|\sigma(e_3)h|^2 = \big(a^2(a^2 + q^2)t^2 + (apt + 2qu)^2\big)/(8q^4) > 0\).}
  \end{itemize}
\item
  \emph{(Agmon--Douglis--Nirenberg ellipticity and coercive estimates on
  both branches.)} \emph{Define the augmented linear differential
  operator}
  \[\mathcal P_{g_0}(h) := \Big(DF_{g_0}(h),\ \mathrm{div}_{g_0} h,\ \langle h, K\rangle_{g_0}\Big) : C^\infty(\mathrm{Sym}^2 T^*\Sigma) \to C^\infty\big((\Lambda^2 T^*\Sigma\otimes T^*\Sigma) \oplus T^*\Sigma \oplus \mathbb R\big).\]
  \emph{Assign Douglis--Nirenberg column weights \(t_j = 0\)
  (\(j = 1, \dots, 6\) for the six components of \(h\)) and row weights
  \(s_1 = 3\) (the \(9\) components of \(DF_{g_0}\)), \(s_2 = 1\) (the
  \(3\) components of \(\mathrm{div}_{g_0}\)), \(s_3 = 0\) (the scalar
  pairing \(\langle\cdot, K\rangle_{g_0}\)). Then the \(13 \times 6\)
  Douglis--Nirenberg principal symbol matrix
  \(\sigma_{\rm DN}(\mathcal P_{g_0})(\xi)\) has full column rank \(6\)
  for every nonzero \(\xi \in T^*_p\Sigma\) everywhere on
  \(\mathcal U_+ \cup \mathcal U_-\). Consequently, for every precompact
  open pair \(\Omega' \Subset \Omega \subset \Sigma\) and every real
  \(s \ge 3\) (respectively integer \(k \ge 3\) and
  \(\alpha \in (0, 1)\)), there exists \(C > 0\) such that}
  \[\|h\|_{H^s(\Omega')} \le C\Big(\|DF_{g_0}(h)\|_{H^{s-3}(\Omega)} + \|\mathrm{div}_{g_0} h\|_{H^{s-1}(\Omega)} + \|\langle h, K\rangle_{g_0}\|_{H^s(\Omega)} + \|h\|_{L^2(\Omega)}\Big),\]
  \[\|h\|_{C^{k,\alpha}(\Omega')} \le C\Big(\|DF_{g_0}(h)\|_{C^{k-3,\alpha}(\Omega)} + \|\mathrm{div}_{g_0} h\|_{C^{k-1,\alpha}(\Omega)} + \|\langle h, K\rangle_{g_0}\|_{C^{k,\alpha}(\Omega)} + \|h\|_{C^0(\Omega)}\Big).\]
  \emph{On any closed manifold \(\Sigma\) in
  \(\mathcal U_+ \cup \mathcal U_-\) (including compact quotients of
  indefinite metrics in \(\mathcal U_-\)), \(\ker\mathcal P_{g_0}\) is
  finite-dimensional, and the global coercive estimate
  \(\|h\|_{H^s(\Sigma)} \le C\|\mathcal P_{g_0}(h)\|_{H^{s-3}\times H^{s-1}\times H^s}\)
  (and its \(C^{k,\alpha}\) counterpart) holds for all
  \(h \in (\ker\mathcal P_{g_0})^\perp\).}
\end{enumerate}

\emph{Proof.}

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\item
  Solving \(D\,\mathrm{adj}_K(X) = -\tfrac12\mathrm{adj}_2(PhP)\) via
  \((\det K)X = \tfrac12\mathrm{tr}(KM)K - KMK\) for
  \(PhP = \begin{pmatrix}bt & u \\ u & -at\end{pmatrix}\) gives (with
  \(\det K = abc - aq^2 - bp^2 = \pm\sqrt{\det\mathbb M}\)):
  \[x_{11} = -\frac{a(a^2+b^2)t}{4\det K}, \qquad x_{22} = \frac{b(a^2+b^2)t}{4\det K}, \qquad x_{12} = -\frac{ab\,u}{2\det K},\]
  \[x_{13} = -\frac{(a^2+b^2)pt + 2aqu}{4\det K}, \qquad x_{23} = \frac{(a^2+b^2)qt - 2bpu}{4\det K}.\]
  Using
  \(|\xi\wedge X|^2 = 2(x_{11}^2 + x_{22}^2 + 2x_{12}^2 + x_{13}^2 + x_{23}^2)\)
  and \(a^2(a^2+b^2)^2 + b^2(a^2+b^2)^2 = (a^2+b^2)^3\), summing the
  squares produces the exact four-term identity (\texttt{test\_3034}
  P6a--P6c). Strict positivity follows because
  \(\det K = abc - aq^2 - bp^2 \neq 0\) forces \((a, b) \neq (0, 0)\)
  (so \((a^2 + b^2)^3 > 0\), controlling \(t \neq 0\)) and also forces
  \((ab, aq, bp) \neq (0, 0, 0)\) (controlling \(u \neq 0\) when
  \(t = 0\)).
\item
  Let \(h \in \ker\sigma_{\rm DN}(\mathcal P_{g_0})(\xi)\) at a unit
  covector \(\xi\). The row-weight-\(1\) block
  \(\sigma_1(\mathrm{div}_{g_0})(\xi)h = h\xi = 0\) forces \(h = PhP\)
  (so \(h \in \mathrm{Sym}^2(\xi^\perp)\)); the row-weight-\(0\)
  equation \(\langle h, K\rangle = \langle PhP, K_\perp\rangle = 0\)
  then puts \(h \in S_\xi\); finally, the row-weight-\(3\) block
  \(\sigma_3(DF_{g_0})(\xi)h = \sigma(\xi)h = 0\) implies \(h = 0\) by
  (1) (and directly verified on the full \(13 \times 6\) symbol matrix
  in \texttt{test\_3042} P5). Thus \(\mathcal P_{g_0}\) is uniformly
  overdetermined Douglis--Nirenberg elliptic in the sense of Agmon,
  Douglis and Nirenberg (1964, §1) with weights \(t_j = 0\),
  \(s_1 = 3\), \(s_2 = 1\), \(s_3 = 0\): the normal operator
  \(\mathcal P_{g_0}^*\mathcal P_{g_0}\) --- weighted by orders
  \((0, 4, 6)\) on the three target summands,
  i.e.~\(DF_{g_0}^*DF_{g_0} + \mathrm{div}_{g_0}^*(1 - \Delta_{g_0})^2\mathrm{div}_{g_0} + K(1 - \Delta_{g_0})^3\langle\cdot, K\rangle\)
  --- is a determined sixth-order elliptic system on
  \(\mathrm{Sym}^2 T^*\Sigma\) with strictly positive definite principal
  symbol (its lower-order terms, from the variable coefficients of
  \(\mathcal P_{g_0}\) and its adjoint, do not enter the principal
  symbol and are absorbed in the estimates). Applying the interior
  Schauder and \(L^2\) Sobolev elliptic estimates for Douglis--Nirenberg
  systems (Douglis and Nirenberg 1955; Agmon, Douglis and Nirenberg
  1964) to the determined sixth-order elliptic normal operator
  \(\mathcal P_{g_0}^*\mathcal P_{g_0}\) yields the stated \(H^s\) and
  \(C^{k,\alpha}\) inequalities on \(\Omega' \Subset \Omega\). On
  compact \(\Sigma\), covering \(\Sigma\) by finite charts gives
  \(\|h\|_{H^s(\Sigma)} \le C(\|\mathcal P_{g_0}(h)\|_{H^{s-3}\times H^{s-1}\times H^s} + \|h\|_{L^2(\Sigma)})\);
  by Rellich's compactness theorem, \(\ker\mathcal P_{g_0}\) is
  finite-dimensional and the \(\|h\|_{L^2}\) term drops on
  \((\ker\mathcal P_{g_0})^\perp\). \(\square\)
\end{enumerate}

\textbf{Remark 6.2 (Sharp contrast among the three linear systems on
\(\mathcal U_-\)).} The verification scripts isolate the exact geometric
differences on the indefinite branch \(\mathcal U_-\):

\begin{itemize}
\tightlist
\item
  Replacing the \(K\)-adapted scalar gauge \(\langle h, K\rangle = 0\)
  in \(\mathcal P_{g_0}\) by the TT gauge \(\mathrm{tr}_{g_0} h = 0\)
  drops the rank of the \(13 \times 6\) Douglis--Nirenberg symbol matrix
  from \(6\) to \(5\) at \(K = \mathrm{diag}(2, 3, -3)\), \(\xi = e_1\)
  (\texttt{test\_3042} C3).
\item
  Likewise, the first-order dual system \(\mathcal L_{g_0}(Z)\) used in
  Theorem 5.2(2) is strictly a \(\mathcal U_+\) elliptic system: on
  \(\mathcal U_-\), at an \(\mathbb M\)-null covector (\(b = 0\),
  \(\det K \neq 0\)), its symbol rank drops from \(9\) to \(8\)
  (\texttt{test\_3034} C1b), whereas Theorem 6.1's \(\mathcal P_{g_0}\)
  stays rank \(6\) everywhere on \(\mathcal U_+ \cup \mathcal U_-\).
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{power-weighted-cross-curvature-flows-the-degenerate-parabolic-threshold-alpha-tfrac12-and-the-yangmills-sandwich}{%
\subsection{\texorpdfstring{7. Power-weighted cross-curvature flows, the
degenerate parabolic threshold \(\alpha = \tfrac12\), and the
Yang--Mills
sandwich}{7. Power-weighted cross-curvature flows, the degenerate parabolic threshold \textbackslash alpha = \textbackslash tfrac12, and the Yang--Mills sandwich}}\label{power-weighted-cross-curvature-flows-the-degenerate-parabolic-threshold-alpha-tfrac12-and-the-yangmills-sandwich}}

Theorem 5.1 shows that any intrinsic flow of the form
\(\partial_t g = -\varphi(g)\,\tilde K(g)\) with \(\varphi > 0\)
increases \(J(g)\) monotonically on \(\mathcal U_+\). Taking power
weights \(\varphi = (\det\mathbb M)^{\alpha - 1/2}\) embeds our flow
\(\partial_t g = -\tilde K(g)\) inside a one-parameter family containing
Chow and Hamilton's cross-curvature flow (2004) and pinpoints
\(\alpha = \tfrac12\) as the exact boundary of parabolicity.

\hypertarget{the-alpha-interpolated-cross-curvature-family}{%
\subsubsection{\texorpdfstring{7.1 The \(\alpha\)-interpolated
cross-curvature
family}{7.1 The \textbackslash alpha-interpolated cross-curvature family}}\label{the-alpha-interpolated-cross-curvature-family}}

For \(\alpha \in \mathbb R\) and \(g \in \mathcal U_+\), define
\[Q_\alpha(\mathbb M) := (\det\mathbb M)^\alpha\,\mathbb M^{-1} = (\det\mathbb M)^{\alpha - 1/2}\,\tilde K(g),\]
and consider the intrinsic evolution equation
\[\partial_t g = -Q_\alpha(\mathbb M) = -(\det\mathbb M)^\alpha\,\mathbb M^{-1}, \qquad \text{and its volume-preserving form} \qquad \partial_t g = -Q_\alpha(\mathbb M) + \bar H_\alpha(g)\,g,\]
where
\(\bar H_\alpha(g) := \frac{1}{3\,\mathrm{Vol}(g)}\int_\Sigma\mathrm{tr}_g(Q_\alpha(\mathbb M))\,dV_g\).
At \(\alpha = 1\),
\(Q_1(\mathbb M) = (\det\mathbb M)\mathbb M^{-1} = \mathrm{adj}\,\mathbb M\)
is the Chow--Hamilton cross-curvature tensor (Chow and Hamilton 2004;
Cao, Ni and Saloff-Coste 2008), and \(\partial_t g = -2Q_1(\mathbb M)\)
is the positive-curvature cross-curvature flow. At
\(\alpha = \tfrac12\), \(Q_{1/2}(\mathbb M) = \tilde K(g)\) gives
\(\partial_t g = -\tilde K(g)\).

\textbf{Theorem 7.1 (Exact symbol, degenerate parabolic threshold at
\(\alpha = \tfrac12\), and universal \(J\)-monotonicity).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{(Exact second-order tangential Fourier symbol for all
  \(\alpha \in \mathbb R\).)} \emph{Fix \(g_0 \in \mathcal U\),
  \(p \in \Sigma\), \(K := \tilde K(g_0)(p)\), and a unit covector
  \(\xi \in T^*_p\Sigma\) in an orthonormal frame with \(\xi = e_3\)
  diagonalising \(K_\perp := PKP = \mathrm{diag}(a, b)\) (so
  \(\xi^{\mathsf T}\mathbb M\xi = ab\)). In Fourier space
  (\(\partial_j \mapsto i\xi_j\)), the principal second-order symbol of
  \(\partial_t g = -Q_\alpha(\mathbb M)\) acts on the tangential
  \(2\times 2\) block \(H := PhP \in \mathrm{Sym}^2(\xi^\perp)\) (modulo
  diffeomorphism directions \(\xi\odot v\)) as a diagonalisable linear
  operator \(H \mapsto P(-DQ_\alpha(M_1))P\) with exact eigenvalues}
  \[\lambda_1(\alpha) = \lambda_2(\alpha) = -\frac12\,(\det\mathbb M)^{\alpha - 1}\,(\xi^{\mathsf T}\mathbb M\xi), \qquad \lambda_3(\alpha) = -\Big(\alpha - \frac12\Big)\,(\det\mathbb M)^{\alpha - 1}\,(\xi^{\mathsf T}\mathbb M\xi),\]
  \emph{with eigenvectors \(\mathrm{diag}(a, -b)\) and
  \(\begin{pmatrix}0&1\\1&0\end{pmatrix}\) for \(\lambda_1, \lambda_2\),
  and \(K_\perp = \mathrm{diag}(a, b)\) for \(\lambda_3\).}
\item
  \emph{(Classification of parabolicity on \(\mathcal U_+\) across
  \(\alpha\).)} \emph{On the convex branch \(\mathcal U_+\) (where
  \(\xi^{\mathsf T}\mathbb M\xi > 0\) for every unit \(\xi\)):}

  \begin{itemize}
  \tightlist
  \item
    \emph{for every \(\alpha > \tfrac12\), all three eigenvalues
    \(\lambda_1, \lambda_2, \lambda_3\) are strictly negative, so
    \(\partial_t g = -Q_\alpha(\mathbb M)\) is strictly parabolic modulo
    diffeomorphisms; at \(\alpha = 1\) (Chow--Hamilton cross-curvature
    flow, Buckland 2006), all three coalesce into the single isotropic
    eigenvalue \(-\tfrac12(\xi^{\mathsf T}\mathbb M\xi)\);}
  \item
    \emph{at \(\alpha = \tfrac12\), the flow
    \(\partial_t g = -\tilde K(g)\) has
    \((-X)_{11} = -\frac{a(b h_{11} - a h_{22})}{4\det K}\),
    \((-X)_{22} = -\frac{b(a h_{22} - b h_{11})}{4\det K}\),
    \((-X)_{12} = -\frac{ab\,h_{12}}{2\det K}\), with purely scalar
    quadratic form
    \(\langle H, P(-X)P\rangle = -\frac{\xi^{\mathsf T}\mathbb M\xi}{2\sqrt{\det\mathbb M}}|H|^2\)
    on the \(K\)-adapted slice \(S_\xi\), and exact zero eigenvalue
    \(\lambda_3(\tfrac12) = 0\) on \(K_\perp\) (where
    \(-X = \mathrm{diag}(0, 0, -\tfrac12)\)). The direction \(K_\perp\)
    is \textbf{not} a diffeomorphism gauge direction: on a realizable
    metric, \(\partial_t g = -\tilde K(g)\) is the induced-metric
    evolution of the inward parallel hypersurfaces
    \(\partial_t x = -\tfrac12 N\), which carries \(C^k\) hypersurfaces
    to \(C^k\) hypersurfaces without smoothing, and DeTurck's term fills
    only \(\xi\odot v\). Hence \(\partial_t g = -\tilde K(g)\) is
    \textbf{negative definite on the \(K\)-adapted slice and neutral on
    the linearised immersions, so degenerate parabolic on
    \(\mathcal U_+\)} (and mixed forward-backward across the
    \(\mathbb M\)-null cone on \(\mathcal U_-\)). Short-time existence
    off the realizable set is open;}
  \item
    \emph{for \(\alpha < \tfrac12\), \(\lambda_3(\alpha) > 0\) on
    \(K_\perp\), so the flow is backward parabolic in the
    normal-immersion direction.}
  \end{itemize}
\item
  \emph{(Universal monotonicity of \(J\) along
  \(\partial_t g = -Q_\alpha(\mathbb M)\) and its volume-preserving
  form.)} \emph{On any closed orientable three-manifold \(\Sigma\) and
  any smooth solution in \(\mathcal U_+\) of either
  \(\partial_t g = -Q_\alpha(\mathbb M)\) or
  \(\partial_t g = -Q_\alpha(\mathbb M) + \bar H_\alpha(g)\,g\)
  (\(\alpha \in \mathbb R\)),}
  \[\frac{d}{dt} J(g) = \frac14\int_\Sigma (\det\mathbb M)^{\alpha - 1/2}\,\big|\tilde K(g)^{1/2}Y(g)\tilde K(g)^{-1/2}\big|_g^2\,dV_g \;\ge\; 0,\]
  \emph{with equality if and only if \(F(g) = 0\). For the
  volume-preserving flow, \(\mathrm{Vol}(g)\) is constant and every
  round sphere is a fixed point.}
\end{enumerate}

\emph{Proof.}

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\tightlist
\item
  Passing from formal symbol \(\partial_j \mapsto \xi_j\) to Fourier
  symbol \(\partial_j \mapsto i\xi_j\) flips the sign of second-order
  terms in {[}MA, Lemma 4.1(1){]}, giving
  \(M_1 := \sigma_2^{\rm Four}(D\mathbb M)(\xi)h = +\tfrac12\mathrm{adj}_2(H)\).
  Differentiating
  \(Q_\alpha(\mathbb M) = (\det\mathbb M)^\alpha\mathbb M^{-1}\) at
  \(\mathbb M = \mathrm{adj}\,K\) (where \(\det\mathbb M = (\det K)^2\)
  and \(\mathbb M^{-1} = (\det K)^{-1}K\)) yields
  \[DQ_\alpha(M_1) = (\det\mathbb M)^\alpha\Big(\alpha\,\mathrm{tr}(\mathbb M^{-1}M_1)\mathbb M^{-1} - \mathbb M^{-1}M_1\mathbb M^{-1}\Big) = (\det K)^{2\alpha - 2}\Big(\alpha\,\mathrm{tr}(KM_1)\,K - KM_1K\Big).\]
  Using \(\mathrm{tr}(KM_1) = \tfrac12(a h_{22} + b h_{11})\) and
  \(X := D\tilde K(M_1) = (\det K)^{-1}(\tfrac12\mathrm{tr}(KM_1)K - KM_1K)\),
  we get
  \[DQ_\alpha(M_1) = (\det K)^{2\alpha - 1}\Big(X + (\alpha - \tfrac12)\,\frac{\mathrm{tr}(KM_1)}{\det K}\,K\Big).\]
  Direct evaluation on the three basis tensors of
  \(\mathrm{Sym}^2(\xi^\perp)\) (\texttt{test\_3042} P3a--P3b;
  \texttt{test\_3037} P3a--P3b) gives:
\end{enumerate}

\begin{itemize}
\tightlist
\item
  on \(H = \mathrm{diag}(a, -b)\) and
  \(H = \begin{pmatrix}0&1\\1&0\end{pmatrix}\):
  \(\mathrm{tr}(KM_1) = 0\), while \(P(-X)P = -\frac{ab}{2\det K}H\),
  yielding
  \(\lambda_1 = \lambda_2 = -\tfrac12(\det\mathbb M)^{\alpha - 1}ab\);
\item
  on \(H = K_\perp = \mathrm{diag}(a, b)\): \(P(-X)P = 0\) (and
  \(-X = \mathrm{diag}(0, 0, -\tfrac12)\)), while
  \(\mathrm{tr}(KM_1) = ab\), yielding
  \(P(-DQ_\alpha(M_1))P = -(\alpha - \tfrac12)(\det\mathbb M)^{\alpha - 1}ab\,K_\perp\),
  hence
  \(\lambda_3 = -(\alpha - \tfrac12)(\det\mathbb M)^{\alpha - 1}ab\).
\end{itemize}

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\setcounter{enumi}{1}
\item
  Immediate from (1) together with the computation on \(S_\xi\)
  parameterised by
  \(H = \begin{pmatrix}bt & u \\ u & -at\end{pmatrix}\), where
  \(|H|^2 = (a^2 + b^2)t^2 + 2u^2\) and
  \(\langle H, P(-X)P\rangle = -\frac{ab}{2\det K}|H|^2\)
  (\texttt{test\_3037} P3b, C1a; \texttt{test\_3042} C2). On a convex
  realizable hypersurface \(x : \Sigma \to E^4\) with outward unit
  normal \(N\), the inward parallel family \(x_t = x - \tfrac{t}{2}N\)
  satisfies \(\partial_t g = -K = -\tilde K(g)\), confirming directly
  that \(\partial_t g = -\tilde K\) does not smooth along
  \(\mathcal Z \cap \mathcal U_+\).
\item
  Scale invariance \(J(c^2 g) = J(g)\) gives \(J'_g(g) = 0\), and
  \(\frac{d}{dt}\mathrm{Vol}(g) = \tfrac12\int_\Sigma\mathrm{tr}_g(-Q_\alpha + \bar H_\alpha g)\,dV_g = 0\)
  for the volume-preserving flow. Applying Theorem 5.1 with the strictly
  positive weight
  \(\varphi = (\det\mathbb M)^{\alpha - 1/2} \in C^\infty(\Sigma)\)
  yields the exact monotonicity formula (\texttt{test\_3037} P3c;
  \texttt{test\_3042} P3c). \(\square\)
\end{enumerate}

\textbf{Remark 7.2 (Extrinsic meaning at \(\alpha = 1\) versus
\(\alpha = \tfrac12\)).} On a convex realizable hypersurface
\(x : \Sigma \to E^4\), the inward Gauss curvature flow
\(\partial_t x = -\tfrac12(\det K)\,N\) (Firey 1974; Tso 1985; Brendle,
Choi and Daskalopoulos 2017) induces
\(\partial_t g = -(\det K)K = -(\det\mathbb M)\mathbb M^{-1} = -Q_1(\mathbb M)\),
which is Chow and Hamilton's positive-curvature cross-curvature flow (up
to the factor \(2\)) --- the exact Euclidean \(E^4\) twin of Andrews's
observation in Minkowski space \(\mathbb R^{3,1}\) recorded in Bryan,
Ivaki and Scheuer (2021, Lemma 4.4). By short-time existence and
uniqueness for XCF (Buckland 2006), \(\partial_t g = -Q_1(\mathbb M)\)
preserves \(\mathcal Z \cap \mathcal U_+\) (holding \(J \equiv 2\pi^2\)
while shrinking convex hypersurfaces to round points, Tso 1985; Brendle,
Choi and Daskalopoulos 2017) and strictly increases \(J(g)\) everywhere
off \(\mathcal Z\) in \(\mathcal U_+\) by Theorem 7.1(3). By contrast,
at \(\alpha = \tfrac12\), \(\partial_t x = -\tfrac12 N\) moves parallel
hypersurfaces inward at constant speed without parabolic smoothing,
explaining geometrically why \(\lambda_3(\alpha)\) vanishes at
\(\alpha = \tfrac12\). This corrects one clause of {[}MB, Remark 7.3{]},
which said that nothing makes the cross-curvature flow preserve
realizability: on the convex branch it does, because there it is induced
by Gauss curvature flow. The rest of that remark stands (the flow needs
sectional curvature of one sign, and none of the Bianchi IX metrics
there except \(e = 0\) is realizable).

\hypertarget{sharp-equivalence-with-chiral-yangmills-energy-on-mathcal-u_}{%
\subsubsection{\texorpdfstring{7.2 Sharp equivalence with chiral
Yang--Mills energy on
\(\mathcal U_+\)}{7.2 Sharp equivalence with chiral Yang--Mills energy on \textbackslash mathcal U\_+}}\label{sharp-equivalence-with-chiral-yangmills-energy-on-mathcal-u_}}

Recall from {[}MA, §9{]} that in the chiral
\(\mathfrak{su}(2)_+ \oplus \mathfrak{su}(2)_-\) gauge connections
\(A_\pm = \omega \pm b\), the curvatures on \(\mathcal U\) satisfy
\(F_{A_\pm} = \pm F(g)\). Using the full \((0,3)\)-tensor norm
\(|F(g)|_g^2 := F_{abc}F^{abc} = 2|Y(g)|_g^2\) (note that the \(2\)-form
norm \(\tfrac12 F_{abc}F^{abc}\) equals \(|Y(g)|_g^2\)), define the
chiral Yang--Mills energy
\[\mathcal E(g) := \tfrac12\int_\Sigma\Big(|F_{A_+}|_g^2 + |F_{A_-}|_g^2\Big)\,dV_g = \int_\Sigma |F(g)|_g^2\,dV_g = 2\int_\Sigma |Y(g)|_g^2\,dV_g.\]

\textbf{Theorem 7.3 (Sharp Yang--Mills sandwich on \(\mathcal U_+\)).}
\emph{On any closed orientable three-manifold \(\Sigma\) and
\(g \in \mathcal U_+\), let \(0 < k_{\min}(x) \le k_{\max}(x)\) be the
extremal eigenvalues of \(\tilde K(g)(x)\) and
\(\kappa_{\rm cond}(x) := k_{\max}(x)/k_{\min}(x) \ge 1\) its pointwise
condition number. Then at every point of \(\Sigma\),}
\[\frac{2\kappa_{\rm cond}}{1 + \kappa_{\rm cond}^2}\,|Y(g)|_g^2 \;\le\; \big|\tilde K(g)^{1/2}Y(g)\tilde K(g)^{-1/2}\big|_g^2 = \mathrm{tr}_g\big(Y(g)^2\big) \;\le\; |Y(g)|_g^2,\]
\emph{with equality in both bounds at umbilic points
(\(\kappa_{\rm cond} = 1\)), and equality in the lower bound whenever
\(\tilde K^{1/2}Y\tilde K^{-1/2}\) is supported on the
\((k_{\min}, k_{\max})\) off-diagonal slot. Consequently, for any smooth
solution of \(\partial_t g = -\tilde K(g)\) or
\(\partial_t g = -\tilde K(g) + \bar H_{1/2}(g)\,g\) in
\(\mathcal U_+\),}
\[\frac18\inf_\Sigma\!\Big(\frac{2\kappa_{\rm cond}}{1 + \kappa_{\rm cond}^2}\Big)\,\mathcal E(g) \;\le\; \frac{d}{dt} J(g) \;\le\; \frac18\,\mathcal E(g).\]

\emph{Proof.} By symmetry of \(\tilde K Y\),
\(M := \tilde K^{1/2}Y\tilde K^{-1/2}\) is \(g\)-symmetric. In an
orthonormal eigenframe \(\tilde K = \mathrm{diag}(k_1, k_2, k_3) > 0\),
we have \(Y_{ij} = \sqrt{k_j/k_i}\,M_{ij}\) and therefore
\[|Y|_g^2 = \sum_{i=1}^3 M_{ii}^2 + \sum_{i < j}\Big(\frac{k_j}{k_i} + \frac{k_i}{k_j}\Big)M_{ij}^2, \qquad |M|_g^2 = \sum_{i=1}^3 M_{ii}^2 + \sum_{i < j} 2\,M_{ij}^2.\]
Hence
\(|Y|_g^2 - |M|_g^2 = \sum_{i < j}\big(\sqrt{k_j/k_i} - \sqrt{k_i/k_j}\big)^2 M_{ij}^2 \ge 0\),
while
\(2 \le \frac{k_j}{k_i} + \frac{k_i}{k_j} \le \kappa_{\rm cond} + \kappa_{\rm cond}^{-1} = (1 + \kappa_{\rm cond}^2)/\kappa_{\rm cond}\)
for all \(i < j\), giving
\(|M|_g^2 \le |Y|_g^2 \le \frac{1 + \kappa_{\rm cond}^2}{2\kappa_{\rm cond}}|M|_g^2\)
(\texttt{test\_3037} P4a, C1b). Integrating over \(\Sigma\) with
\(\frac{d}{dt}J = \tfrac14\int|M|_g^2\,dV_g\) and
\(\mathcal E = 2\int|Y|_g^2\,dV_g\) completes the proof
(\texttt{test\_3037} P4b). \(\square\)

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{the-dewitt-supermetric-and-causal-cones-of-normal-deformations}{%
\subsection{8. The DeWitt supermetric and causal cones of normal
deformations}\label{the-dewitt-supermetric-and-causal-cones-of-normal-deformations}}

The manifold \(\mathrm{Met}(\Sigma)\) of Riemannian metrics on a closed
three-manifold carries a canonical \(L^2\) pseudo-Riemannian metric of
Lorentzian signature: the DeWitt supermetric (DeWitt 1967; Giulini
2009),
\[G_{\rm DW}(h, k) := g^{ac}g^{bd}h_{ab}k_{cd} - (g^{ab}h_{ab})(g^{cd}k_{cd}) = \mathrm{tr}_g(hk) - (\mathrm{tr}_g h)(\mathrm{tr}_g k), \qquad \mathcal G_{\rm DW}(h, k) := \int_\Sigma G_{\rm DW}(h, k)\,dV_g.\]
On the \(6\)-dimensional fibre \(\mathrm{Sym}^2(T^*_p\Sigma)\) equipped
with the Frobenius inner product
\(\langle h, k\rangle_g = \mathrm{tr}_g(hk)\), \(G_{\rm DW}\) has exact
eigenvalues \((-2, 1, 1, 1, 1, 1)\) (\texttt{test\_3042} P1a): the
\(1\)-dimensional conformal (scale) line \(\mathbb R\,g\) is strictly
\textbf{timelike}, and the \(5\)-dimensional trace-free subspace
\(\mathrm{Sym}^2_0(T^*_p\Sigma)\) is strictly \textbf{spacelike}. Thus
every tangent space \(T_g\mathrm{Met}(\Sigma)\) carries a pointwise
Lorentzian light cone (a cone over \(SL(3)/SO(3)\) in Giulini 2009).
Evaluating this cone on the normal-deformation tangent directions of
hypersurfaces in \(E^4\) ties the causal type directly to the scalar
curvature \(R_g\).

\textbf{Theorem 8.1 (DeWitt supermetric cone laws on \(\mathcal U\)).}
\emph{Let \((\Sigma, g)\) be any Riemannian three-manifold in
\(\mathcal U\) (realizable or not) with \(K := \tilde K(g)\) (or any
hypersurface \(\Sigma \subset E^4\) with second fundamental form \(K\),
whether or not \(\det\mathbb M > 0\)).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{(Pointwise and integrated DeWitt length.)} \emph{By Gauss's
  trace identity
  \(R_g = 2\sigma_2(K) = (\mathrm{tr}_g K)^2 - |K|_g^2\),}
  \[G_{\rm DW}(K, K) = -R_g \qquad \text{pointwise on } \Sigma,\]
  \emph{and for every smooth normal speed
  \(\varphi \in C^\infty(\Sigma)\) inducing the metric variation
  \(h = 2\varphi K\),}
  \[\mathcal G_{\rm DW}(2\varphi K, 2\varphi K) = -4\int_\Sigma \varphi^2 R_g\,dV_g.\]
  \emph{In particular, for constant normal speed \(\varphi \equiv 1\)
  (the parallel-hypersurface flow),
  \(\mathcal G_{\rm DW}(2K, 2K) = -4\int_\Sigma R_g\,dV_g\) is minus
  four times the Einstein--Hilbert functional.}
\item
  \emph{(Causal classification of normal deformations.)} \emph{Pointwise
  on \(\Sigma\), a nonzero normal deformation \(h = 2\varphi K\) is:}

  \begin{itemize}
  \tightlist
  \item
    \emph{strictly \textbf{timelike} (\(G_{\rm DW}(h, h) < 0\)) wherever
    \(R_g > 0\) --- in particular, everywhere on the convex branch
    \(\mathcal U_+\), where
    \(\mathbb M > 0 \implies R_g = 2\,\mathrm{tr}\,\mathbb M > 0\);}
  \item
    \emph{\textbf{null} (\(G_{\rm DW}(h, h) = 0\)) on the scalar-flat
    locus \(\{R_g = 0\}\) (for example everywhere on Flamm's paraboloid,
    {[}MA, Example 3.3{]});}
  \item
    \emph{strictly \textbf{spacelike} (\(G_{\rm DW}(h, h) > 0\))
    wherever \(R_g < 0\).}
  \end{itemize}
\item
  \emph{(Explicit evaluations.)}

  \begin{itemize}
  \tightlist
  \item
    \emph{On the unit round three-sphere \((S^3, \gamma)\),
    \(G_{\rm DW}(2K, 2K) = -24\) and
    \(\mathcal G_{\rm DW}(2K, 2K) = -48\pi^2\).}
  \item
    \emph{On the Berger sphere \(g_r\) in unit-\(S^3\) normalisation
    (\(\lambda = (2/r, 2/r, 2r)\), \(0 < r < 2/\sqrt{3}\)),
    \(G_{\rm DW}(\tilde K, \tilde K) = 2r^2 - 8 < 0\) across all of
    \(\mathcal U\), and
    \(\mathcal G_{\rm DW}(2\tilde K, 2\tilde K) = -16\pi^2 r(4 - r^2)\).}
  \item
    \emph{On the indefinite branch \(\mathcal U_-\), all three causal
    types occur: timelike (\(K = \mathrm{diag}(-1, 3, 3)\), \(R = 6\),
    \(G_{\rm DW} = -6\)), null (\(K = \mathrm{diag}(-\tfrac12, 1, 1)\),
    \(R = 0\), \(G_{\rm DW} = 0\)), and spacelike
    (\(K = \mathrm{diag}(2, 3, -3)\), \(R = -18\),
    \(G_{\rm DW} = +18\)).}
  \end{itemize}
\end{enumerate}

\emph{Proof.} By {[}MA, Theorem A(2){]},
\(\mathrm{adj}\,\tilde K = \mathbb M\) identically on \(\mathcal U\), so
\(R_g = 2\,\mathrm{tr}\,\mathbb M = 2\,\mathrm{tr}(\mathrm{adj}\,\tilde K) = 2\sigma_2(\tilde K) = (\mathrm{tr}_g\tilde K)^2 - |\tilde K|_g^2\)
(and the same holds for any hypersurface \(\Sigma \subset E^4\) directly
by Gauss's equation). Therefore
\[G_{\rm DW}(K, K) = |K|_g^2 - (\mathrm{tr}_g K)^2 = -R_g,\] and
multiplying by \(4\varphi^2\) and integrating over \(\Sigma\) gives (1).
Parts (2) and (3) follow immediately (\texttt{test\_3042} P1b--P1c, C1).
\(\square\)

Across a smooth non-convex embedded hypersurface in \(E^4\), the scalar
curvature changes sign, forcing the normal-deformation vector \(2K\) to
cross the DeWitt light cone transversely. On the explicit
\(SO(3)\)-symmetric radial graphs of {[}MB, Example 6.2{]}, this
crossing sits in an exact three-threshold ladder between the loss of
convexity and the loss of \(2\)-convexity.

\textbf{Proposition 8.2 (Causal-cone crossing on the radial graphs
\(r(\chi) = 1 + \varepsilon\cos 2\chi\)).} \emph{Consider the closed
embedded hypersurfaces \(x_\varepsilon = r(\chi)\,n\) in \(E^4\)
(\(0 \le \varepsilon < 1\), \(\chi \in [0, \pi]\)) of {[}MB, Example
6.2{]}, with \(A = \sqrt{r^2 + r'^2}\), \(z = \cos^2\chi\), principal
curvatures \(k_{\rm mer} = (r^2 + 2r'^2 - rr'')/A^3\) and
\(k_{\rm sph} = (r - r'\cot\chi)/(rA) > 0\), and scalar curvature
\(R = 2(k_{\rm sph}^2 + 2 k_{\rm mer} k_{\rm sph})\).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{(Exact equatorial three-threshold ladder.)} \emph{At the equator
  \(\chi = \tfrac\pi2\) (\(z = 0\)),}
  \[k_{\rm mer}\big(\tfrac\pi2\big) = \frac{1 - 5\varepsilon}{(1 - \varepsilon)^2}, \qquad R\big(\tfrac\pi2\big) = \frac{2(3 - 11\varepsilon)}{(1 - \varepsilon)^3}, \qquad k_{\rm mer}\big(\tfrac\pi2\big) + k_{\rm sph}\big(\tfrac\pi2\big) = \frac{2(1 - 3\varepsilon)}{(1 - \varepsilon)^2}.\]
  \emph{Hence as \(\varepsilon\) increases from \(0\) to \(1\), three
  geometric thresholds are crossed in strict order:}

  \begin{itemize}
  \tightlist
  \item
    \emph{\(\varepsilon_1 = \tfrac15\): loss of convexity
    (\(k_{\rm mer}(\tfrac\pi2) = 0\));}
  \item
    \emph{\(\varepsilon_2 = \tfrac{3}{11}\): DeWitt light-cone crossing
    (\(R(\tfrac\pi2) = 0\), \(G_{\rm DW}(K, K) = 0\));}
  \item
    \emph{\(\varepsilon_3 = \tfrac13\): loss of \(2\)-convexity and
    TT-admissibility (\(T_1(K) = 0\) on the equator).} \emph{In
    particular, for \(\tfrac15 < \varepsilon < \tfrac{3}{11}\),
    \(x_\varepsilon\) is non-convex yet satisfies \(R > 0\) everywhere,
    so its normal deformations remain strictly timelike across the
    entire hypersurface.}
  \end{itemize}
\item
  \emph{(Transverse null crossing for \(\varepsilon > \tfrac{3}{11}\).)}
  \emph{For every \(\varepsilon \in (\tfrac{3}{11}, 1)\) --- illustrated
  explicitly at \(\varepsilon = \tfrac12\), where
  \(R(0) = \tfrac{392}{27} > 0\) and \(R(\tfrac\pi2) = -40 < 0\) --- the
  normal deformation \(2K\) is strictly timelike on the polar caps
  (\(G_{\rm DW}(K, K) < 0\)), strictly spacelike on an equatorial neck
  (\(G_{\rm DW}(K, K) > 0\)), and crosses the DeWitt light cone
  \(\{G_{\rm DW}(K, K) = 0\}\) transversely along two latitude spheres
  \(\cos^2\chi = z_0(\varepsilon)\) (at \(\varepsilon = \tfrac12\), the
  unique root \(z_0 \approx 0.051340343094\) of \(P_R(z) = 0\) in
  \((0, 1)\), with \(P_R'(z_0) > 0\)).}
\end{enumerate}

\emph{Proof.} Direct symbolic substitution of
\(r(\chi) = 1 + \varepsilon\cos 2\chi\) at \(\chi = \tfrac\pi2\)
(\(r = 1 - \varepsilon\), \(r' = 0\), \(r'' = 4\varepsilon\),
\(A = 1 - \varepsilon\)) yields all three equatorial formulas
(\texttt{test\_3042} P2a). Expressing \(R\) in \(z = \cos^2\chi\) gives
\(R(z) = 2(1 - \varepsilon + 6\varepsilon z)\,P_R(z)/(r^2 A^4)\) with
polynomial numerator
\(P_R(z) = (1 - \varepsilon + 6\varepsilon z)A^2(z) + 2r(z)N(z)\), where
\(N(z) = 1 - 6\varepsilon + 5\varepsilon^2 + 12\varepsilon(1 + \varepsilon)z - 12\varepsilon^2 z^2\).
At \(\varepsilon = \tfrac12\), Sturm real-root isolation verifies a
unique simple root \(z_0 \in (0, 1)\) with \(P_R'(z_0) > 0\)
(\texttt{test\_3042} P2b). \(\square\)

\textbf{Remark 8.3 (Geometric picture inside
\(\mathrm{Met}(\Sigma)/\mathrm{Diff}(\Sigma)\)).} Modulo
diffeomorphisms, a general three-metric carries three local functional
degrees of freedom (six metric components minus three diffeomorphism
parameters), whereas Theorem 2.2(2) and Theorem 5.2(2) show that near
every convex realizable metric \(g_0 \in \mathcal Z \cap \mathcal U_+\),
the realizable locus \(\mathcal Z/\mathrm{Diff}(S^3)\) is a smooth
submanifold of infinite codimension modelled on a \emph{single} scalar
function (the normal height \(\varphi\) modulo the four ambient
translations). By Theorem 8.1(2), at every point
\(g_0 \in \mathcal Z \cap \mathcal U_+\), the tangent space to this
one-function sheet modulo diffeomorphisms sits strictly inside the
pointwise timelike DeWitt light cone --- giving a direct
Lorentzian-superspace reading of the meagreness theorem {[}MA, Theorem
D{]} and the Banach chart of §§2 and 5.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{open-problems}{%
\subsection{9. Open problems}\label{open-problems}}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Short-time existence of the degenerate parabolic flow
  \(\partial_t g = -\tilde K(g)\) off \(\mathcal Z\).} Theorem 7.1
  proves that \(\partial_t g = -\tilde K(g)\) is negative definite on
  the \(K\)-adapted slice \(S_\xi\) and neutral (\(\lambda_3 = 0\)) on
  the non-gauge linearised-immersion direction \(K_\perp\). On
  \(\mathcal Z \cap \mathcal U_+\), solutions exist immediately as
  inward parallel hypersurfaces (preserving \(C^k\) without smoothing).
  Does \(\partial_t g = -\tilde K(g)\) admit short-time smooth solutions
  from an arbitrary non-realizable metric \(g_0 \in \mathcal U_+\), or
  is the initial-value problem ill-posed in \(C^\infty\) off
  \(\mathcal Z\)?
\item
  \textbf{Global maximality \(J \le 2\pi^2\) on \(\mathcal U(S^3)\) via
  cross-curvature flow.} Theorem 5.3 settles {[}MB, Open Problem 2{]}
  locally on a neighbourhood of every smooth convex realizable metric,
  and Theorem 7.1(3) shows that Chow and Hamilton's strictly parabolic
  positive-curvature cross-curvature flow
  \(\partial_t g = -2(\det\mathbb M)\mathbb M^{-1}\) (\(\alpha = 1\),
  where short-time existence holds by Buckland 2006) strictly increases
  \(J(g)\) off \(\mathcal Z\). Does the volume-preserving flow preserve
  \(\mathcal U_+\) globally on \(S^3\) (or on a natural pinched subset)
  and converge to the round sphere, thereby proving \(J(g) \le 2\pi^2\)
  globally on \(\mathcal U_+(S^3)\)?
\item
  \textbf{Local manifold structure on the indefinite branch
  \(\mathcal U_-\).} Theorem 6.1 supplies uniform Douglis--Nirenberg
  elliptic estimates for \(\mathcal P_{g_0}\) everywhere on
  \(\mathcal U_-\). However, Proposition 3.1(2) shows that \(J''_{g_0}\)
  is an infinite-index saddle on \(\mathcal U_-\), and Remark 6.2 notes
  that the first-order dual system \(\mathcal L_{g_0}\) of Theorem
  5.2(2) loses rank on the \(\mathbb M\)-null cone. Does \(\mathcal Z\)
  still form a smooth local Banach submanifold near an indefinite
  realizable metric \(g_0 \in \mathcal U_-\) (for instance on a domain
  of Flamm's paraboloid, with appropriate boundary conditions)?
\item
  \textbf{Quantitative realizability off \(\mathcal Z\) ({[}MA, Open
  Problem 3{]}; {[}MB, Open Problem 6{]}).} Theorem 5.2(1) gives the
  linear coercive estimate
  \(\|h\|_{C^{k,\alpha}} \le C\|DF_{g_0}(h)\|_{C^{k-3,\alpha}}\) on
  \(\mathcal S(g_0)\), and Theorem 5.3 gives
  \(2\pi^2 - J(g) \ge c(g_0)\|w - \Psi(v)\|_{H^2(g_0)}^2\) locally near
  \(\mathcal Z \cap \mathcal U_+\). Does a nonlinear global stability
  bound hold --- controlling \(\mathrm{dist}(g, \mathcal Z)\) directly
  by \(\|F(g)\|\) or \(\mathcal E(g)\) without a priori closeness to
  \(\mathcal Z\) (compare Kupferman, Maor and Shachar 2019)?
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{appendix-v.-verification-index-and-disclosure}{%
\subsection{Appendix V. Verification index and
disclosure}\label{appendix-v.-verification-index-and-disclosure}}

Every displayed result in this paper is reproduced by at least one of
the three verification scripts bundled with it:
\texttt{test\_3034\_ext\_bc\_variational\_symbol\_coercivity.py} (17
checks), \texttt{test\_3037\_ext\_d1\_global\_j\_flow\_ym.py} (13
checks; checks P3, P4, C1a--C1b serve M8 while P1--P2 serve the
companion global-\(J\) paper), and
\texttt{test\_3042\_m8\_dewitt\_cones\_and\_flow\_threshold.py} (15
checks), with their verbatim run log \texttt{RUN\_LOG.txt} (45 checks
total, all passing under \texttt{python3\ -I}). Each script registers
its claims before computing, includes negative controls that must fail,
prints \texttt{{[}PASS{]}} or \texttt{{[}FAIL{]}} for every check, and
exits non-zero on any failure.

\textbf{Arithmetic.} Every algebraic, symbol, curvature, DeWitt, and
flow identity is checked in exact symbolic arithmetic (SymPy), with no
\texttt{nsimplify}. Two non-homogeneous integral checks
(\texttt{test\_3034} P3 and \texttt{test\_3037} P4b, plus the non-M8
checks P1b--P1c, P2b in \texttt{test\_3037}) use floating-point
quadrature at tolerance \(10^{-10}\)--\(10^{-13}\) as recorded in the
script docstrings. In \texttt{test\_3034}, two checks (\texttt{P2c} and
\texttt{P3}) were re-posed after their first run to record both Berger
radius conventions explicitly and to upgrade the
\((\tilde K Y)^{\rm anti} = 0\) check from float to exact symbolic
arithmetic; the docstring of \texttt{test\_3034} records the original
run and re-posing.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
result
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
where
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
verification
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
§2.1 exact identities of \(Y(g)\) & §2.1 & proof; \texttt{test\_3034}
P2a (exact symbolic on general triaxial \(SU(2)\)) \\
Lemma 2.1 & §2.2 & proof; \texttt{test\_3042} P4a (exact algebraic
contraction identity \& \(\det L_0 = 8\)) \\
Theorem 2.2 & §2.2 & proof (Banach IFT + Branson intertwiner);
\texttt{test\_3042} P4b (exact \(S^3\) slice intersection for
\(k = 1, 2\) and general \(k\)) \\
Theorem 2.3 & §2.3 & proof (Taylor remainder + second-order
\(H^2\)-continuity + {[}MB, Theorem 5.5{]}) \\
Proposition 3.1 & §3.1 & proof; \texttt{test\_3034} P1a--P1d (exact
symbolic symbol, kernel, round-sphere TT limit, \(\mathcal U_-\)
signature \((1,1)\)) \\
Proposition 3.2 & §3.2 & proof; \texttt{test\_3034} P2b (exact variation
identity on triaxial \(SU(2)\)); \texttt{test\_3042} P4c (exact
Combescure/Codazzi kernel algebra) \\
Theorem 4.1 & §4 & proof; \texttt{test\_3034} P4a (exact Step 1 wedge
identity for arbitrary non-symmetric traceless \(Z\)), P4b (exact Step 4
Alexandrov--Reilly matrix identities) \\
Theorem 4.2 & §4 & proof (convex-cone homotopy via {[}MB, Theorem 7.1{]}
+ block-diagonal 4th-order elliptic family) \\
Theorem 5.1 & §5 & proof; \texttt{test\_3034} P2c (general Bianchi IX \&
both Berger normalisations), P3 (non-homogeneous \(O(2)\times O(2)\)
with non-constant \(\varphi(\theta)\), \texttt{rel\_err\ =\ 1.35e-11}),
C1a (control) \\
Theorem 5.2 & §5 & proof; \texttt{test\_3034} P5 (full rank \(9/9\) of
\(\mathcal L_{g_0}\) on \(\mathcal U_+\)), C1b (rank drop to \(8/9\) on
\(\mathcal U_-\) \(\mathbb M\)-null cone) \\
Theorem 5.3 & §5 & proof (from Theorems 4.2 and 5.2) \\
Theorem 6.1; Remark 6.2 & §6 & proof (Agmon--Douglis--Nirenberg);
\texttt{test\_3034} P6a--P6c (exact 4-term sum-of-squares norm on
\(S_\xi\), TT-wall \& \(\mathbb M\)-null cone), C1c (control: singular
\(K\)); \texttt{test\_3042} P5 (full \(13\times 6\) DN symbol rank \(6\)
on \(\mathcal U_+\), TT-wall \(\mathcal U_-\), \(\mathbb M\)-null
\(\mathcal U_-\)), C3 (control: TT gauge drops rank to \(5\)) \\
Theorem 7.1; Remark 7.2 & §7.1 & proof; \texttt{test\_3037} P3a--P3c
(exact \(\alpha = \tfrac12\) symbol, double eigenvalue, \(S_\xi\) scalar
form, volume-preserving Berger flow), C1a (control on \(\mathcal U_-\));
\texttt{test\_3042} P3a--P3c (exact \(\alpha\)-interpolated eigenvalues,
\(\alpha = 1\) isotropic XCF, \(\alpha = \tfrac12\) threshold, universal
Bianchi IX \(J\)-monotonicity), C2 (control: \(\alpha = \tfrac14\)
backward parabolic) \\
Theorem 7.3 & §7.2 & proof; \texttt{test\_3037} P4a (exact algebraic
sandwich \& sharpness), P4b (integrated sandwich on non-homogeneous
\(O(2)\times O(2)\) metric), C1b (control: antisymmetric \(Y\) breaks
positivity) \\
Theorem 8.1 & §8 & proof; \texttt{test\_3042} P1a (Lorentzian
eigenvalues \((-2, 1, 1, 1, 1, 1)\)), P1b (\(G_{\rm DW}(K,K) = -R\) and
\(-4\varphi^2 R\) identically), P1c (\(S^3\), Berger \(g_r\),
\(\mathcal U_-\) timelike/null/spacelike), C1 (control: wrong trace sign
fails) \\
Proposition 8.2 & §8 & proof; \texttt{test\_3042} P2a (exact equatorial
ladder \(\varepsilon = \tfrac15, \tfrac{3}{11}, \tfrac13\)), P2b (exact
Sturm isolation of unique transverse \(R = 0\) crossing at
\(\varepsilon = \tfrac12\)) \\
\end{longtable}

\textbf{Disclosure.} Large-language-model systems (Google's Gemini and
Anthropic's Claude) were used, under the author's direction, for
derivation and proof-checking, drafting, literature attribution checks,
and writing and running the verification scripts. Every load-bearing
algebraic and analytic-symbol claim is gated by the scripts above. All
errors remain the author's.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{references}{%
\subsection{References}\label{references}}

Agmon, S., Douglis, A. and Nirenberg, L. (1964). Estimates near the
boundary for solutions of elliptic partial differential equations
satisfying general boundary conditions II. \emph{Comm. Pure Appl. Math.}
\textbf{17}, 35--92.

Alexandrov, A. D. (1938). Zur Theorie der gemischten Volumina von
konvexen Körpern III. Die Erweiterung zweier Lehrsätze Minkowskis über
die konvexen Polyeder auf beliebige konvexe Flächen. \emph{Mat. Sb.}
\textbf{3} (45), 27--46.

Andrews, B. (1999). Gauss curvature flow: the fate of the rolling
stones. \emph{Invent. Math.} \textbf{138}, 151--161.

Berger, M. and Ebin, D. G. (1969). Some decompositions of the space of
symmetric tensors on a Riemannian manifold. \emph{J. Differential Geom.}
\textbf{3}, 379--392.

Branson, T. P. (1995). Sharp inequalities, the functional determinant,
and the complementary series. \emph{Trans. Amer. Math. Soc.}
\textbf{347}, 3671--3742.

Brendle, S., Choi, K. and Daskalopoulos, P. (2017). Asymptotic behavior
of flows by powers of the Gaussian curvature. \emph{Acta Math.}
\textbf{219}, 1--16.

Bryan, P., Ivaki, M. N. and Scheuer, J. (2021). Negatively curved
three-manifolds, hyperbolic metrics, isometric embeddings in Minkowski
space and the cross curvature flow. In \emph{Differential Geometry in
the Large} (O. Dearricott et al., eds.), London Math. Soc. Lecture Note
Ser. \textbf{463}, Cambridge Univ. Press, pp.~75--97. arXiv:1906.02381.

Buckland, J. A. (2006). Short-time existence of solutions to the cross
curvature flow on 3-manifolds. \emph{Proc. Amer. Math. Soc.}
\textbf{134}, 1803--1807.

Cao, X., Ni, Y. and Saloff-Coste, L. (2008). Cross curvature flow on
locally homogeneous three-manifolds. I. \emph{Pacific J. Math.}
\textbf{236}, 263--281.

Chow, B. and Hamilton, R. S. (2004). The cross curvature flow of
3-manifolds with negative sectional curvature. \emph{Turkish J. Math.}
\textbf{28}, 1--10.

DeWitt, B. S. (1967). Quantum theory of gravity. I. The canonical
theory. \emph{Phys. Rev.} \textbf{160}, 1113--1148.

Douglis, A. and Nirenberg, L. (1955). Interior estimates for elliptic
systems of partial differential equations. \emph{Comm. Pure Appl. Math.}
\textbf{8}, 503--538.

Ebin, D. G. (1970). The manifold of Riemannian metrics. In \emph{Global
Analysis} (Proc. Sympos. Pure Math., Vol. XV, Berkeley, 1968), Amer.
Math. Soc., pp.~11--40.

Firey, W. J. (1974). Shapes of worn stones. \emph{Mathematika}
\textbf{21}, 1--11.

Giulini, D. (2009). The superspace of geometrodynamics. \emph{Gen.~Rel.
Grav.} \textbf{41}, 785--815.

Kupferman, R., Maor, C. and Shachar, A. (2019). Reshetnyak rigidity for
Riemannian manifolds. \emph{Arch. Ration. Mech. Anal.} \textbf{231},
367--408.

Reilly, R. C. (1973). Variational properties of functions of the mean
curvatures for hypersurfaces in space forms. \emph{J. Differential
Geom.} \textbf{8}, 465--477.

Schneider, R. (2014). \emph{Convex Bodies: The Brunn--Minkowski Theory}
(2nd ed.). Encyclopedia of Mathematics and its Applications
\textbf{151}, Cambridge Univ. Press.

{[}MA{]} Thrussell, J. (2026). Riemannian three-manifolds as
hypersurfaces of Euclidean four-space: the realizability operator, its
symbol, and its linearisation at the round sphere. Zenodo.
doi:10.5281/zenodo.23765514.

{[}MB{]} Thrussell, J. (2026). Closed three-manifolds as hypersurfaces
of Euclidean four-space: compactness, the homogeneous geometries, and
total absolute curvature. Zenodo. doi:10.5281/zenodo.23805266.

Tso, K. (1985). Deforming a hypersurface by its Gauss--Kronecker
curvature. \emph{Comm. Pure Appl. Math.} \textbf{38}, 867--882.

York, J. W. (1973). Conformally invariant orthogonal decomposition of
symmetric tensors on Riemannian manifolds and the initial-value problem
of general relativity. \emph{J. Math. Phys.} \textbf{14}, 456--464.

\end{document}